\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Complex central configurations of the planar five-body problem at special masses},
  pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\one}{\mathbb{1}}

\newcommand{\val}{\operatorname{val}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\lab}[1]{\mathsf{#1}}
\newcommand{\pc}[1]{\mathsf{#1}}
\newcommand{\cert}{\ensuremath{^{\dagger}}}

\begin{document}

\title[Complex central configurations at special masses]{Complex central configurations of the planar\\ five-body problem at special masses}
\author{Tejasvi Singh Tomar}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}

\begin{abstract}
We study the complex solution sets of the polynomial system for planar central configurations of five bodies, modulo rotations, at the masses $(1,4,4,4,4)$, $(1,1,4,4,4)$ and $(9,36,36,36,4)$, where the proof of finiteness for all positive masses in a companion paper counts the real central configurations. At $(1,4,4,4,4)$ the solution set is the union of $36$ explicit, pairwise disjoint irreducible curves and a finite set; the curves contain the modified Roberts continuum of Albouy and Kaloshin, up to relabelling the bodies, but none of their points is a positive central configuration. At $(1,1,4,4,4)$ the solution set is finite, and at $(9,36,36,36,4)$ the potential, which is positive at every central configuration, vanishes identically on every curve in the solution set, so these curves contain no positive central configuration. Finiteness at these masses, their positive multiples and their permutations therefore follows without a count. We also show that at positive masses two of the limit diagrams of Albouy and Kaloshin occur only for masses on finitely many explicit curves in the projective space of masses.
\end{abstract}

\maketitle
\enlargethispage{3pt}

\section{Introduction}\label{sec:intro}

A configuration of $n$ distinct points in the plane with positive masses is a \emph{central configuration} if the Newtonian force on each body points towards the centre of mass and is proportional to its distance from it. Smale's sixth problem asks whether, for every choice of positive masses, there are finitely many central configurations up to similarity \cite{Sma98}. Hampton and Moeckel proved this for four bodies \cite{HM06}, and Albouy and Kaloshin for five bodies in the plane when the masses lie outside a closed algebraic subset of codimension two \cite{AK12}. The author's paper \cite{Tom26} proves finiteness for five bodies in the plane at all positive masses, and Chen and Tong \cite{CT26} state the same theorem and give a different proof.

Albouy and Kaloshin consider the complexified equations. Infinitely many central configurations give an algebraic curve of complex solutions. Along such a curve the valuations of the mutual distances at the places at infinity sum to zero, and only the singular places of \cite[\S2.4]{Tom26} contribute to the sum. At a singular place the bodies approach one of the sixteen limit diagrams of \cite[Fig.~11]{AK12}, and most diagrams force polynomial conditions on the masses. However, part of the exceptional set of \cite{AK12} cannot be avoided by an argument on the complexified equations alone. Roberts found a continuum of central configurations for the masses $(1,1,1,1,-\frac14)$ \cite{Rob99}. Albouy and Kaloshin observe that changing the signs of $m_5$ and of the four distances $r_{k5}$ turns it into a continuum of solutions of their system with the masses $(4,4,4,4,1)$ \cite[p.~543 and Remark~8]{AK12}, the \emph{modified Roberts continuum}. These solutions are not central configurations, since the distances $r_{k5}$ are negative square roots. The separation by linear functionals of \cite{Tom26}, described below, does not settle the masses on the rays through $(1,4,4,4,4)$, $(1,1,4,4,4)$ and $P_1=(9,36,36,36,4)$, and \cite{Tom26} treats these masses and their permutations by counting the real central configurations, following Moczurad and Zgliczy\'nski \cite{MZ19,MZ26}.

In this paper we study the complex solution sets at these masses. Let $Y_m$ be the slice of \cite[\S2.2]{Tom26}. It is an affine variety whose points are the solutions of the system of \cite{AK12} without the condition $y_1=y_2$, which normalizes the rotations, taken modulo the complex rotations; each of its points corresponds to two solutions of the system with this condition. Let $U=\sum_{k<l}m_km_lr_{kl}^{-1}$ be the potential, which is constant on every irreducible curve in $Y_m$ \cite[Lemma~2]{AK12}.

\begin{theorem}\label{thm:A}
Let $m=(1,4,4,4,4)$. The slice $Y_m$ is the union of $36$ pairwise disjoint irreducible curves, $18$ of genus $3$ and $18$ rational, and a finite set. Through the correspondence of \cite[Lemma~2.2(a)]{Tom26} between the points of $Y_m$ and the solutions of the system of \cite{AK12}, the curves contain the modified Roberts continuum, carried to these masses by the exchange of bodies $1$ and $5$, and no point of the curves corresponds to a positive normalized central configuration.
\end{theorem}

\begin{theorem}\label{thm:B}
Let $m=(1,1,4,4,4)$. The slice $Y_m$ is finite.
\end{theorem}

\begin{theorem}\label{thm:P1}
Let $m$ be a positive multiple of a permutation of $P_1=(9,36,36,36,4)$. Then $U\equiv0$ on every irreducible curve in $Y_m$.
\end{theorem}

\begin{corollary}\label{cor:finite}
Let $m$ be a positive multiple of a permutation of $(1,4,4,4,4)$, of $(1,1,4,4,4)$ or of $P_1$. Then the planar five-body problem with masses $m$ has finitely many central configurations up to similarity.
\end{corollary}

\begin{proof}
By \cite[Lemma~2.2(c)]{Tom26} the number of central configurations up to similarity does not change under positive scaling and permutation of the masses. A central configuration gives two positive normalized central configurations \cite[Lemma~2.1]{Tom26}. At $(1,4,4,4,4)$ these lie in the finite set of Theorem~\ref{thm:A}. At $(1,1,4,4,4)$ they lie in the finite set $Y_m$. At $P_1$, Theorem~\ref{thm:P1} says that $P_1$ is settled in the sense of \cite[\S2.3]{Tom26}, and a settled mass vector has finitely many central configurations \cite[Corollary~2.5]{Tom26}.
\end{proof}

Corollary~\ref{cor:finite} is a case of the finiteness theorem of \cite{Tom26}, and of the one stated in \cite{CT26}. In \cite{Tom26} it follows at these masses from the counts of \cite[Theorems~10.1, 10.2 and~10.7]{Tom26}, which give the numbers of central configurations. Here Theorems~\ref{thm:A}--\ref{thm:P1} give it without a count. Six of the $36$ curves at $(1,4,4,4,4)$ have infinitely many real points, and only the signs of the distances exclude them (Proposition~\ref{prop:real}).

We also prove a statement on places of diagrams $1$ and $4$ of \cite[Fig.~11]{AK12} at arbitrary positive masses (Theorem~\ref{thm:torque}). At such a place with triangle $T$, the torque identity of \cite[\S5.0]{AK12} shows that the leading potential between $T$ and the other two bodies vanishes. Together with the condition of \cite{AK12} on the masses of $T$, this confines the masses at which such places occur to finitely many explicit curves in the projective space of masses, three up to relabelling of the bodies.

\subsection*{The method}
We follow \cite{AK12} and \cite{Tom26}. Let $C\subseteq Y_m$ be an irreducible curve. At each singular place $P$ of $C$ the exponents of the mutual distances form a vector $x(P)\in\Q^{10}$, the type of $P$, and a positive combination of the types vanishes. For each diagram and each assignment of the masses to its bodies, \cite{Tom26} determines the possible types. At the special masses we choose one or two linear functionals that are nonnegative on all types that can occur, and positive on each type at which the first one vanishes. Then no curve exists (Lemma~\ref{lem:lex}). The types at which the functionals are negative must be excluded separately, in part by results of \cite{Tom26}. At $(1,4,4,4,4)$ the places of diagram $3$ cannot be excluded: they occur on the $36$ curves. We show by an expansion at the place that a curve with such a place is one of the $36$ curves (Corollary~\ref{cor:d3}). At $(1,1,4,4,4)$ we exclude the places of diagram $6$ that the mass conditions allow, by an expansion to the sixth order (Theorem~\ref{thm:d6B}). At all three mass points we treat diagram $5$ by case analyses of the exponents, and a lemma on triangles of equal masses excludes some places of diagram $7$ (Lemma~\ref{lem:wing}). The curves of Theorem~\ref{thm:A} are explicit, and their real structure shows that none of their points is a positive central configuration (Proposition~\ref{prop:real}).

Theorems~\ref{thm:A} and~\ref{thm:B} concern all irreducible curves in $Y_m$, including those on which $U\equiv0$. Lemma~\ref{lem:allcurves} extends to them the results of \cite{Tom26} on singular places that we need, apart from some ranges of the types and the exclusion of diagram~$16$; \cite{Tom26} states these results for curves with $U\not\equiv0$. Our proofs are by hand, except for the exact polynomial computations of Lemma~\ref{lem:torquepoly} (\S\ref{sec:verification}), although some of the results of \cite{Tom26} that we cite rest on computations.\footnote{The paper \cite{Tom26} cites Theorems~\ref{thm:A}--\ref{thm:P1} and~\ref{thm:torque} in its Remarks~5.43, 10.8 and~10.9, but its proofs do not use them.}

\subsection*{Organization}
In \S\ref{sec:setup} we recall the setting of \cite{Tom26}, and in \S\ref{sec:curves} we construct the $36$ curves. Sections~\ref{sec:d3} and~\ref{sec:d6} contain the expansions at places of diagrams $3$ and $6$, and \S\ref{sec:tri} proves two lemmas on triangles. Sections~\ref{sec:AB} and~\ref{sec:P1} prove Theorems~\ref{thm:A}--\ref{thm:P1}, with diagram $5$ at $(1,1,4,4,4)$ and at $P_1$ in Appendices~\ref{app:d5B} and~\ref{app:d5P1}. Section~\ref{sec:torque} treats diagrams $1$ and $4$, and \S\ref{sec:verification} describes the verification. Appendix~\ref{app:allcurves} contains the proof of Lemma~\ref{lem:allcurves}.

\subsection*{Relation to the work of Chen and Tong}
Some statements of \cite{CT26} on single diagrams overlap our results, and for diagrams~$3$ and~$6$ of \cite[Fig.~11]{AK12} their arguments use computations \cite[Appendix~A]{CT26}. Chen and Tong write the modified Roberts continuum as an explicit curve and state that, because of its real points, curves with real points cannot be excluded at places of diagram~$3$ \cite[Remark~7.14]{CT26}. In their argument positivity enters through the identity $p_{15}=-2p_{13}$ between inverse distances; for our curves it is part of the definition of $\Lambda(\zeta_1,\zeta_2)$ in \S\ref{sec:curves}. Section~7 of \cite{CT26} contains counterparts of Lemmas~\ref{lem:d3a} and~\ref{lem:d3b} for germs: at positive masses a germ of diagram~$3$ forces the masses $(4,4,4,4,1)$ up to scaling \cite[Theorem~7.13]{CT26}, and up to symmetries every such germ is one of $36$ explicit germs \cite[Lemma~7.12 and p.~34]{CT26}. These germs correspond to the branches of \S\ref{ss:branches}, up to the exchange of the two colours. For a curve with such a germ, \cite[Theorem~7.13]{CT26} gives the identities $p_{15}=p_{35}=-2p_{13}$ and $p_{25}=p_{45}=-2p_{24}$, and Corollary~\ref{cor:d3} identifies the curve itself. Theorem~\ref{thm:d6B} is contained in the statement of Chen and Tong that at positive masses no curve has a place of diagram~$6$ \cite[Theorem~9.10]{CT26}. They also state the stronger result that no place of diagram~$1$ or~$4$ exists at positive masses \cite[Theorems~5.13 and~8.2]{CT26}, which contains Theorem~\ref{thm:torque}, and for diagram~$4$ part~(a) of Theorem~\ref{thm:torque} appears in their argument (end of \S\ref{sec:torque}).

\section{Setting}\label{sec:setup}

We use the notation and results of \cite{Tom26}, cited by their numbers. Throughout, $m\in(\R_{>0})^5$.

\subsection{The slice}\label{ss:slice}
A normalized central configuration is a solution $(x,y,\delta)$ of the system \cite[(2.1)]{Tom26} of \cite[p.~540]{AK12}. We write $z=x+iy$, $w=x-iy$, $z_{kl}=z_k-z_l$, $w_{kl}=w_k-w_l$, $p_{kl}=\delta_{kl}$ and $r_{kl}=p_{kl}^{-1}$, so that $p_{kl}^2z_{kl}w_{kl}=1$. The \emph{slice} is the affine variety $Y_m=X_m\cap\{u_1=1\}$, where $X_m\subset\C^{18}$ is the zero set of the eighteen rows
\[
D_{kl}=p_{kl}^2u_{kl}v_{kl}-1,\qquad Z_k=F_k(u)-F_5(u),\qquad W_k=F_k(v)-F_5(v)\qquad(k\le4)
\]
of \cite[(2.2)]{Tom26}, in the unknowns $u=(u_1,\dots,u_4)$, $v=(v_1,\dots,v_4)$ and $p=(p_{kl})_{k<l}$, with $u_5=v_5=0$, $u_k=z_k-z_5$, $v_k=w_k-w_5$ and $F_k(h)=h_k-\sum_{l\ne k}m_lp_{kl}^3(h_k-h_l)$. The functions $u_k$, $v_k$, $u_{kl}$, $v_{kl}$ and $p_{kl}$ vanish nowhere on $X_m$. By \cite[Lemma~2.2]{Tom26}, $X_m\cong\C^*\times Y_m$, the system \cite[(2.1)]{Tom26} has $2|Y_m|$ solutions, and positive scaling of the masses and relabelling of the bodies with their masses induce isomorphisms between the slices, which multiply $U$ by nonzero constants. Let
\[
U=\sum_{k<l}m_km_lp_{kl},\qquad I=\sum_km_ku_kv_k-\frac1M\Big(\sum_km_ku_k\Big)\Big(\sum_km_kv_k\Big),\qquad V=U+\tfrac12I,
\]
with $M=\sum_km_k$. The points of $X_m$ are critical points of $V$ on $\{D_{kl}=0\}$ \cite[Lemma~2.3]{Tom26}. Recall from \cite[Lemma~2.4]{Tom26} that $U=I$ on $X_m$, that $U$ is constant on every irreducible component of $Y_m$, which is \cite[Lemma~2]{AK12}, and that $U>0$ at the point of $Y_m$ given by a real central configuration. A real central configuration corresponds to exactly two positive normalized central configurations \cite[Lemma~2.1]{Tom26}. The mass vector $m$ is \emph{settled} if $Y_m$ contains no irreducible curve on which some $r_{kl}^2$ is non-constant and $U\not\equiv0$. A settled mass vector has finitely many central configurations up to similarity \cite[Corollary~2.5]{Tom26}.

\emph{The colour exchange.} The substitution $(z,w)\mapsto(w,z)$ maps solutions of the first three equations of \cite[(2.1)]{Tom26} to solutions. Followed by the rotation $(u,v)\mapsto(v_1^{-1}u,v_1v)$ of \cite[Lemma~2.2(a)]{Tom26}, it defines the involution
\[
\sigma_c(u,v,p)=(v/v_1,\ v_1u,\ p)
\]
of $Y_m$. It fixes every $p_{kl}$.

\subsection{Places and types}\label{ss:places}
Let $C\subseteq Y_m$ be an irreducible curve. We use the places at infinity of $C$, the singular places, the exponents $e(f)$ and the expansions of \cite[\S\S2.4, 3.1]{Tom26}. For a pair $kl$ put $\zeta_{kl}=e(z_{kl})$, $\omega_{kl}=e(w_{kl})$ and $x_{kl}=e(r_{kl})=\frac12(\zeta_{kl}+\omega_{kl})$. The \emph{type} of a singular place $P$ is $x(P)=(x_{kl})_{k<l}\in\Q^{10}$, with the pairs ordered $12,13,\dots,45$. The type is a positive multiple of $(-\val_P\,p_{kl})_{k<l}$, and the types satisfy the \emph{balancing condition}
\begin{equation}\label{eq:bal}
\sum_{P\ \text{singular}}d_P\,x(P)=0,\qquad d_P>0
\end{equation}
\cite[(3.1)]{Tom26}. A singular place has one of the sixteen diagrams of \cite[Fig.~11]{AK12}, up to relabelling of the bodies and exchange of the colours \cite[\S2.5]{Tom26}. We use the inputs from \cite{AK12} listed in \cite[\S2.6]{Tom26}. We use directly Proposition~1 of \cite{AK12} and the mass conditions (23), (29), (32), (36) and (40) of \cite[\S8]{AK12}. The others, among them the rules of \cite[\S3]{AK12}, Proposition~4 of \cite{AK12} and the facts of \cite[\S\S8.7 and~8.9]{AK12}, enter through the cited results of \cite{Tom26}. For a body $j$ we put $Q_j=\{1,\dots,5\}\setminus\{j\}$. For a triple $T$ let $P_T$ be the complementary pair, and for a set $A$ of bodies let $\mathrm{tri}(A)$ be its set of pairs. We use the following points of $\R^{10}$ of \cite[\S3.2]{Tom26}.
\begin{itemize}
\item $\pc a_1(T)$, the type of diagram $2$: $0$ on $\mathrm{tri}(T)$ and on $P_T$, $-2$ on the six other pairs.
\item $\pc h(s;D_1|D_2)$, the type of diagram $3$ with centre $s$ and diagonals $D_1$, $D_2$, a partition of $Q_s$ into two pairs: $0$ on the four other pairs of $Q_s$ (the sides), $-2$ on $D_1$, $D_2$ and on the four pairs $ks$.
\item $\pc v(s;A|B)$ and $\pc v_7(a,b)$, the types of diagrams $6$ and $7$ with centre $s$ and wings $A$, $B$, triples with $A\cap B=\{s\}$: $\pc v_7(a,b)$ is $a$ on $\mathrm{tri}(A)$, $b$ on $\mathrm{tri}(B)$ and $\tfrac32(a+b)-2$ on the four cross pairs, and $\pc v(s;A|B)=\pc v_7(0,0)$.
\item $\pc u_A(c)$, the type of diagram $10$, with wings as above: $1$ on $\mathrm{tri}(A)$, $c$ on $\mathrm{tri}(B)$ and $\tfrac{3c-1}2$ on the cross pairs.
\item $\pc u_c(j)$ and $\sigma_k(j)(t)$, the types of diagram $14$ with isolated body $j$, and $\pc b_k(j)$, the type of diagram $15$, for $k\in Q_j$: $\pc u_c(j)$ is $1$ on $\mathrm{tri}(Q_j)$ and $c$ on the four pairs $ij$; $\pc b_k(j)$ is $1$ on $\mathrm{tri}(Q_j)$, $0$ on $kj$ and $-\tfrac12$ on $ij$ for $i\in Q_j\setminus k$; and $\sigma_k(j)(t)=(1-t)\,\pc u_0(j)+t\,\pc b_k(j)$.
\end{itemize}
At a place of diagram~$5$ with $zw$-triangle $T$, each of the other two bodies $X$ has no stroke to $T$. In each colour, say $z$, either all $\zeta_{Xt}$, $t\in T$, are equal and less than $1$ ($X$ is $z$-far), or all $\zeta_{Xt}\ge1$ and at most one of them is larger than $1$ ($X$ is $z$-near), and $X$ is not near in both colours \cite[Lemma~3.4]{Tom26}. With $\bar\omega<1$ the common far exponent in the other colour and $s$ the exceptional exponent, the \emph{modes} of $X$ relative to $T$ are \textup{F}, with $x_{Xt}=c<1$ for all $t$; \textup{Z1}, with $x_{Xt}=\frac{1+\bar\omega}2$ for all $t$; \textup{Zs}$_{t_0}$, with $x_{Xt_0}=\frac{s+\bar\omega}2$ and $x_{Xt}=\frac{1+\bar\omega}2$ for $t\ne t_0$, where $s>1$; and \textup{W1} and \textup{Ws}$_{t_0}$, the same with the colours exchanged. The parameters satisfy $s<2$, $s+\bar\omega<2$, $2s+\bar\omega<3$ and $2s+3\bar\omega<5$. The colour exchange $\sigma_c$ maps a singular place to a singular place with the same type, and exchanges the colours of its diagram.

By Lemma~\ref{lem:allcurves}(c) below, the exponents at every singular place satisfy the rules of \cite[Lemma~3.2]{Tom26}, which we recall. The strokes, circles and $zw$-edges are those of the diagram \cite[\S2.5]{Tom26}. For every pair $kl$:
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item $\zeta_{kl},\omega_{kl}\ge-2$, $\zeta_{kl}+3\omega_{kl}\le4$ and $3\zeta_{kl}+\omega_{kl}\le4$. Hence $\zeta_{kl},\omega_{kl}\le2$ and $-2\le x_{kl}\le1$.
\item There is a $z$-stroke $kl$ if and only if $\zeta_{kl}+3\omega_{kl}=4$, and a $w$-stroke if and only if $3\zeta_{kl}+\omega_{kl}=4$.
\item On a $z$-stroke, $\zeta_{kl}=3x_{kl}-2$, $\omega_{kl}=2-x_{kl}$ and $0\le x_{kl}\le1$. On a $w$-stroke, $\omega_{kl}=3x_{kl}-2$ and $\zeta_{kl}=2-x_{kl}$.
\item $x_{kl}=1$ if and only if $kl$ is a $zw$-edge. A $z$-stroke is maximal \textup{(}its ends are not $z$-close, \cite[Def.~6]{AK12}\textup{)} if and only if $x_{kl}=0$.
\item In every triangle $klm$ the minimum of $\zeta_{kl},\zeta_{lm},\zeta_{mk}$ is attained at least twice, and the same holds for $\omega$.
\item If $k$ is $z$-circled and $l$ is not, then $\zeta_{kl}=-2$. If $\zeta_{kl}=2$, then $\omega_{kl}=-2$ and $kl$ is a $w$-stroke.
\end{enumerate}

The results of \cite{Tom26} on singular places that we cite are stated there for \emph{nontrivial} curves, on which $U\not\equiv0$ and some $r_{kl}^2$ is non-constant \cite[\S2.3]{Tom26}. The second condition holds for every irreducible curve. Lemma~\ref{lem:allcurves} lists those that we apply to every irreducible curve, and Appendix~\ref{app:allcurves} checks where $U$ enters their proofs. In their proofs the first condition enters only through \cite[Lemma~3.3]{Tom26}, which says that at a singular place some $x_{kl}$ is at most $0$. We apply the other results of \cite{Tom26} on singular places only to curves with $U\not\equiv0$, in \S\ref{sec:P1} and Appendix~\ref{app:d5P1}.

\begin{lemma}\label{lem:allcurves}
Let $C\subseteq Y_m$ be an irreducible curve.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Some $r_{kl}^2$ is non-constant on $C$. A place at infinity at which some $p_{kl}$ has a zero or a pole is singular. The balancing condition \eqref{eq:bal} holds, and $C$ has a singular place.
\item Let $P$ be a singular place of $C$, with the bodies numbered as in \cite[Fig.~11]{AK12}. If the diagram of $P$ is not $5$, then $x(P)$ is as in \cite[Table~1]{Tom26}, except for four diagrams. For diagram $7$, $x(P)=\pc v_7(a,b)$ with $0<a,b<1$. For diagram $10$, $x(P)=\pc u_A(c)$ with $0<c<1$. For diagram $14$, $x(P)=\pc u_c(5)$ with $0\le c<1$, or $\sigma_k(5)(t)$ with $k\in Q_5$ and $0<t<1$. For diagram $16$, $x_{kl}(P)=1$ for all pairs. If the diagram is $5$, with $zw$-triangle $T$, then $x_{kl}(P)=1$ on the pairs of $T$, and each of the other two bodies is in one of the modes of \cite[Lemma~3.4]{Tom26} relative to $T$.
\item The conclusions of \cite[Lemmas~3.1, 3.2, 3.4, 3.6 and~3.7, Theorem~3.9, Corollary~5.19, Theorem~5.37 and Proposition~7.1]{Tom26} hold at every singular place of $C$, and so do the statements of the proof of \cite[Theorem~3.9]{Tom26} in \cite[Appendix~C]{Tom26}. So does \cite[Theorem~3.13]{Tom26}, with the point $\pc u_0(j)$ of part~(a) replaced by $\pc u_c(j)$, $0\le c<1$. In particular no singular place of $C$ has type $\pc b_k(j)$, diagram $9$ or diagram $2$. At every singular place of $C$ the mass conditions of \cite[\S8]{AK12} given in the proof of \cite[Theorem~3.12]{Tom26} hold for its diagram and labelling.
\end{enumerate}
\end{lemma}

\begin{proof}
See Appendix~\ref{app:allcurves}.
\end{proof}

In particular, at a place of diagram $14$ with isolated body $j$ the leading coefficients of the cluster $Q_j$ solve the system $\mathrm{K14}(m_{Q_j})$ of \cite[(3.2)]{Tom26}. By \cite[Lemma~9.5]{Tom26}, $\mathrm{K14}(1,1,1,\nu)$ with $\nu>0$ has a solution for exactly six values of $\nu$, none of them in $\{1,\frac14,\frac19\}$.

\begin{lemma}\label{lem:lex}
Let $C\subseteq Y_m$ be an irreducible curve, and let $f$, $g$ be linear forms on $\R^{10}$. It is impossible that $f(x(P))\ge0$ at every singular place $P$ of $C$ and $g(x(P))>0$ at every singular place with $f(x(P))=0$.
\end{lemma}

\begin{proof}
By \eqref{eq:bal}, $\sum_Pd_Pf(x(P))=0$ is a sum of nonnegative terms, so $f(x(P))=0$ at every singular place. Then $\sum_Pd_Pg(x(P))>0$, since $C$ has a singular place by Lemma~\ref{lem:allcurves}(a). This contradicts \eqref{eq:bal}.
\end{proof}

\subsection{Branches and their lifting}\label{ss:lifting}
In \S\S\ref{sec:d3} and~\ref{sec:d6} we will expand the coordinates at places of diagrams $3$ and $6$ in a weighted system. Let $P$ be a singular place of an irreducible curve $C\subseteq Y_m$. After the rotation of \cite[Lemma~3.1]{Tom26}, each coordinate $q\in\{u_k,v_k,p_{kl}\}$ is $\vartheta^{d\,e(q)}y_q(\vartheta)$ with $y_q(0)\ne0$. Suppose that the \emph{weights} $w_q=\frac12e(q)$ are integers, and put $T=\vartheta^{2d}$, so that $q=T^{w_q}y_q$. In each row substitute $q=T^{w_q}y_q$ for every coordinate and divide by the lowest power of $T$. This yields
\[
G_r(T,y)=\sum_{i\ge0}T^iG_{r,i}(y)\qquad(r=1,\dots,18),
\]
with polynomials $G_{r,i}$. Put $e'_q=w_q-w_{u_1}$, $w_q+w_{u_1}$ or $w_q$ for $q$ a $u_k$, a $v_k$ or a $p_{kl}$, and fix a coordinate $f$ with $e'_f=-2$. A \emph{leading solution} is a zero of $G_0=(G_{r,0})_r$ with $y_{u_1}=y_f=1$ and all coordinates nonzero. We write $J_0$ for the $18\times16$ Jacobian matrix of $G_0$ at a leading solution with respect to the sixteen coordinates other than $y_{u_1}$ and $y_f$.

A \emph{branch} is a vector $y(\xi)$ of convergent power series in the eighteen coordinates such that $G(\xi^L,y(\xi))\equiv0$ for an integer $L\ge1$, $y_{u_1}\equiv y_f\equiv1$, and $y(0)$ is a leading solution. We then write $T=\xi^L$.

\begin{lemma}\label{lem:branch}
After a rotation and a change of the local parameter, the coordinates near $P$ are $q=T^{w_q}y_q(\xi)$, where $y$ is a branch.
\end{lemma}

\begin{proof}
This is the proof of \cite[Lemma~E.1]{Tom26}, which treats diagram $2$ with $f=v_1$. A rotation by $y_{u_1}^{-1}$ makes $y_{u_1}\equiv1$. Replacing $T$ by $T'\phi^L$ and rotating by $\phi^{-Lw_{u_1}}$ turns $y_q$ into $\phi^{Le'_q}y_q$, and the equation $\phi^{-2L}y_f(\xi\phi)=1$ has a convergent solution $\phi(\xi)$ with $\phi(0)^{2L}=y_f(0)$ by the implicit function theorem. The rows vanish on $X_m$, so $G(\xi^L,y(\xi))\equiv0$, and setting $\xi=0$ we obtain $G_0(y(0))=0$.
\end{proof}

Let $y_0$ be a leading solution with $\rank J_0=16$, and let $R$ be a set of sixteen rows such that $J_0[R]$ is invertible. Define $y_1,y_2,\dots\in\C^{16}$, vectors in the sixteen coordinates other than $y_{u_1}$, $y_f$, by
\[
y_n=-J_0[R]^{-1}\beta_n[R],\qquad\beta_n=\big[T^n\big]\,G\Big(T,\ y_0+\sum_{k<n}y_kT^k\Big),
\]
where $[T^n]$ is the coefficient of $T^n$, and put $\eta_{R,n}=J_0[R^c]\,y_n+\beta_n[R^c]\in\C^2$, where $R^c$ is the set of the two other rows.

\begin{lemma}\label{lem:lift}
Let $y$ be a branch with $y(0)=y_0$. Then $y$ is a power series in $T$, $y=y_0+\sum_{n\ge1}y_nT^n$, and $\eta_{R,n}=0$ for every $n\ge1$. In particular $y$ is determined by $y_0$. Equivalently to $\eta_{R,n}=0$, $\lambda\cdot\beta_n=0$ for every $\lambda$ in the left kernel of $J_0$.
\end{lemma}

\begin{proof}
Write $y=y_0+\sum_qc_qT^q$ over $q\in\frac1L\Z_{>0}$. The coefficient of $T^q$ in $G(T,y)$ is $J_0c_q$ plus a polynomial in the $c_{q'}$ with $q'<q$, each term of which has exponent $i+q'_1+\dots+q'_r=q$ with $i\in\Z_{\ge0}$. If some $c_q$ with $q\notin\Z$ is nonzero, take the least such $q$. Then every nonzero $c_{q'}$ with $q'<q$ has $q'\in\Z$, so the polynomial vanishes, and $J_0c_q=0$ implies $c_q=0$, since $J_0$ is injective. Hence $y$ is a power series in $T$, and the coefficient of $T^n$ is $J_0c_n+\beta_n$, with $\beta_n$ evaluated at $c_1,\dots,c_{n-1}$. By induction on $n$, the rows $R$ yield $c_n=y_n$, and then the rows $R^c$ yield $\eta_{R,n}=0$. For the last statement, $J_0y_n+\beta_n$ vanishes on $R$ and equals $\eta_{R,n}$ on $R^c$, so $\lambda\cdot\beta_n=\lambda[R^c]\cdot\eta_{R,n}$ for $\lambda$ in the left kernel. The map $\lambda\mapsto\lambda[R^c]$ is injective on the left kernel, since $\lambda[R]J_0[R]=0$ forces $\lambda[R]=0$, and the left kernel has dimension $2$. It is therefore bijective onto $\C^{R^c}$.
\end{proof}

\section{The thirty-six curves}\label{sec:curves}

In this section and the next the masses are $A'=(4,4,4,4,1)$, the image of $(1,4,4,4,4)$ under the exchange of bodies $1$ and $5$, so that body $5$ is light. For cube roots of unity $\zeta_1$, $\zeta_2$ let $\Lambda(\zeta_1,\zeta_2)$ be the affine subspace of the coordinate space of $Y_{A'}$ defined by
\begin{gather*}
p_{12}=p_{34}=\tfrac{\zeta_1}2,\qquad p_{14}=p_{23}=\tfrac{\zeta_2}2,\qquad p_{15}=p_{35}=-2p_{13},\qquad p_{25}=p_{45}=-2p_{24},\\
u_3=-1,\qquad u_4=-u_2,\qquad v_3=-v_1,\qquad v_4=-v_2,
\end{gather*}
and put $\cC'(\zeta_1,\zeta_2)=Y_{A'}\cap\Lambda(\zeta_1,\zeta_2)$. On $\Lambda(\zeta_1,\zeta_2)$ we write $D_1=p_{15}$ and $D_2=p_{25}$. On $Y_{A'}$ the function $\tau=(1+u_2)/(1-u_2)$ is regular, since $u_{12}\ne0$. Let
\[
h_1(\tau)=\frac{\tau}{(\tau+1)(\zeta_1\tau+\zeta_2)},\qquad h_2(\tau)=\frac{\tau}{(\tau-1)(\zeta_2-\zeta_1\tau)} .
\]

\begin{theorem}\label{thm:36}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cC'(\zeta_1,\zeta_2)$ is the set of points of $\Lambda(\zeta_1,\zeta_2)$ with
\begin{gather*}
u_2=\frac{\tau-1}{\tau+1},\qquad v_1=\frac{(\tau+1)(\zeta_1\tau+\zeta_2)}{\tau},\qquad v_2=\frac{(\tau+1)(\zeta_2-\zeta_1\tau)}{\tau},\\
D_1^2=h_1(\tau),\qquad D_2^2=h_2(\tau)
\end{gather*}
and $\tau\in\C\setminus\{0,\pm1,\pm\zeta_2/\zeta_1\}$. Thus $(\tau,D_1,D_2)$ identifies it with an unramified four-sheeted cover of $\C\setminus\{0,\pm1,\pm\zeta_2/\zeta_1\}$.
\item If $\zeta_1\ne\zeta_2$, then $\cC'(\zeta_1,\zeta_2)$ is an irreducible curve of genus $3$. Its smooth completion has twelve places at infinity, two over each of $\tau=0,\infty,\pm1,\pm\zeta_2/\zeta_1$, each of ramification index $2$ over the $\tau$-line.
\item If $\zeta_1=\zeta_2=\zeta$, then $\cC'(\zeta,\zeta)$ is the disjoint union of two irreducible rational curves $\cC^\pm(\zeta)$, defined by $D_1D_2=\pm i\tau/(\zeta(\tau^2-1))$. Each is parametrized by $s=\sqrt\zeta\,(\tau+1)D_1$, which satisfies $s^2=\tau$, and has six places at infinity, $s=0,\infty,\pm1,\pm i$.
\item These twelve curves and their images under the relabellings $(23)$ and $(34)$, which fix $A'$, are $36$ pairwise disjoint irreducible curves in $Y_{A'}$, $18$ of genus $3$ and $18$ rational.
\end{enumerate}
\end{theorem}

We write $\cC_{A'}$ for the union of the $36$ curves and $\cC_A\subset Y_A$, $A=(1,4,4,4,4)$, for its image under the exchange of bodies $1$ and $5$ (\S\ref{ss:slice}).

\begin{proof}
(a) We first reduce the rows. On $\Lambda(\zeta_1,\zeta_2)$ the positions are $z=(1,u_2,-1,-u_2,0)$ and $w=(v_1,v_2,-v_1,-v_2,0)$, so $\sum_km_kz_k=\sum_km_kw_k=0$. The ten rows $D_{kl}$ reduce to four equations, since $p_{12}^2=\zeta_1^2/4=1/(4\zeta_1)$ and likewise on the other sides:
\begin{align*}
(1-u_2)(v_1-v_2)&=4\zeta_1\quad(12,\,34), & (1+u_2)(v_1+v_2)&=4\zeta_2\quad(14,\,23),\\
D_1^2v_1&=1\quad(13,\,15,\,35), & D_2^2u_2v_2&=1\quad(24,\,25,\,45).
\end{align*}
The rows $Z_k$ and $W_k$ vanish identically on $\Lambda(\zeta_1,\zeta_2)$. Indeed, with $p_{kl}^3=\frac18$ on the four sides and $p_{13}=-D_1/2$, $p_{24}=-D_2/2$,
\begin{gather*}
F_1(u)=1-\tfrac12(1-u_2)-\tfrac12(1+u_2)-8p_{13}^3-D_1^3=0,\\
F_2(u)=u_2-\tfrac12(u_2-1)-\tfrac12(u_2+1)-u_2(8p_{24}^3+D_2^3)=0,\\
F_5(u)=4\big(D_1^3(u_1+u_3)+D_2^3(u_2+u_4)\big)=0,
\end{gather*}
and $F_3(u)=F_4(u)=0$ by the symmetry $z\mapsto-z$, $1\leftrightarrow3$, $2\leftrightarrow4$ of $\Lambda(\zeta_1,\zeta_2)$. The functions $F_k(v)$ vanish in the same way. Hence $\cC'(\zeta_1,\zeta_2)$ is defined in $\Lambda(\zeta_1,\zeta_2)$ by the four equations and by the nonvanishing of the coordinates and their differences. With $\tau=(1+u_2)/(1-u_2)$ we have $1-u_2=2/(\tau+1)$ and $1+u_2=2\tau/(\tau+1)$. Then $v_1-v_2=2\zeta_1(\tau+1)$ and $v_1+v_2=2\zeta_2(\tau+1)/\tau$, which give the stated $v_1$ and $v_2$, and $D_1^2=1/v_1=h_1$, $D_2^2=1/(u_2v_2)=h_2$. Since $u_2$ is finite and $u_{12}\ne0$, the function $\tau$ takes neither the value $-1$ nor $\infty$. The values $\tau=0$, $1$, $-\zeta_2/\zeta_1$ and $\zeta_2/\zeta_1$ mean $u_{23}=0$, $u_2=0$, $v_1=0$ and $v_2=0$. For every other $\tau$ and every choice of $D_1$, $D_2$, all coordinates and their differences are nonzero. Since $\tau$, $D_1$ and $D_2$ are regular functions on $Y_{A'}$, the map is an isomorphism onto its image. Neither $h_1$ nor $h_2$ has a zero or a pole over the base, so the cover is unramified.

(b) If $\zeta_1\ne\zeta_2$, then $\zeta_2/\zeta_1$ is a primitive cube root of unity, and $\pm1$, $\pm\zeta_2/\zeta_1$ are four distinct points. None of $h_1$, $h_2$, $h_1h_2$ is a square in $\C(\tau)$: $h_1$ has a simple pole at $-1$, $h_2$ at $1$, and $h_1h_2$ at $\pm1$ and $\pm\zeta_2/\zeta_1$. Hence $\C(\tau)(\sqrt{h_1},\sqrt{h_2})$ has degree $4$ over $\C(\tau)$, and the curve is irreducible. Over each of $0$, $\infty$, $\pm1$, $\pm\zeta_2/\zeta_1$ at least one of $h_1$, $h_2$ has odd order: both have order $1$ at $0$ and at $\infty$, $h_1$ has a simple pole at $-1$ and at $-\zeta_2/\zeta_1$, where $h_2$ is a unit, and the reverse holds at $1$ and $\zeta_2/\zeta_1$. The inertia group therefore has order $2$, and there are two places of index $2$ over each of these six points. By the Riemann--Hurwitz formula, $2g-2=4\cdot(-2)+6\cdot2$, so $g=3$.

(c) If $\zeta_1=\zeta_2=\zeta$, then $h_1=\tau/(\zeta(\tau+1)^2)$, $h_2=-\tau/(\zeta(\tau-1)^2)$ and $h_1h_2=\big(i\tau/(\zeta(\tau^2-1))\big)^2$. Thus $D_1D_2=\pm i\tau/(\zeta(\tau^2-1))$ on $\cC'(\zeta,\zeta)$, and the two signs define disjoint closed subsets. On each of them $D_2$ is determined by $D_1$, and $s=\sqrt\zeta\,(\tau+1)D_1$ satisfies $s^2=\zeta(\tau+1)^2h_1=\tau$. Each of them is therefore isomorphic to $\C\setminus\{0,\pm1,\pm i\}$.

(d) Distinct pairs $(\zeta_1,\zeta_2)$ yield disjoint curves, since $p_{12}$ or $p_{14}$ differs, and $\cC^+(\zeta)\cap\cC^-(\zeta)=\emptyset$ by (c). The relabellings $(23)$ and $(34)$ fix bodies $1$ and $5$, so they act by $u_k\mapsto u_{\sigma(k)}$. The curves above satisfy $u_3=-1$. Their images under $(23)$ satisfy $u_2=-1$, and those under $(34)$ satisfy $u_4=-1$. Two of these conditions together force a collision of two heavy bodies.
\end{proof}

The diagonals of the curves of Theorem~\ref{thm:36}(a)--(c) are the pairs $13$ and $24$; we say that they belong to the \emph{split} $13|24$. Their images under $(23)$ and $(34)$ belong to the splits $12|34$ and $14|23$.

\subsection{The real points}\label{ss:real}
Let $\sigma$ be the composition of complex conjugation with the colour exchange $\sigma_c$ of \S\ref{ss:slice}:
\[
\sigma(u,v,p)=(\bar v/\bar v_1,\ \bar v_1\bar u,\ \bar p),
\]
an antiholomorphic involution of $Y_{A'}$. On configurations it is $(z,w,p)\mapsto(\bar w,\bar z,\bar p)$.

\begin{proposition}\label{prop:real}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The fixed points of $\sigma$ are the points given by real configurations, with real $p_{kl}=\pm1/r_{kl}$. The positive normalized central configurations correspond to fixed points with all $p_{kl}>0$.
\item The thirty of the $36$ curves that lie in a set $\cC'(\zeta_1,\zeta_2)$ with $(\zeta_1,\zeta_2)\ne(1,1)$, or in its image under $(23)$ or $(34)$, contain no fixed point of $\sigma$, and $\sigma$ maps each of them onto another of the $36$ curves.
\item The other six curves, $\cC^\pm(1)$ and their images, are mapped onto themselves. Their fixed points are the points with $|\tau|=1$, $\tau\ne\pm1$. At each of them $p_{13}=-p_{15}/2$, in the labelling of the split $13|24$, so $p_{13}p_{15}<0$.
\end{enumerate}
In particular no point of $\cC_{A'}$, and no point of $\cC_A$, corresponds to a positive normalized central configuration.
\end{proposition}

\begin{proof}
(a) Let $x=\sigma(x)$. Then $p$ is real and $v_1=\bar v_1\bar u_1=\bar v_1$. The row $D_{15}$ shows that $v_1=1/p_{15}^2>0$. With $c=\sqrt{v_1}>0$, the rotated point $z=cu$, $w=c^{-1}v$ satisfies $w=c^{-1}v_1\bar u=c\bar u=\bar z$. This is a real configuration, with real $p_{kl}=\pm1/r_{kl}$. Conversely, a real configuration rotated to $u_1=1$ is fixed by $\sigma$.

(b) The colour exchange maps $\Lambda(\zeta_1,\zeta_2)$ onto itself: $(v/v_1,v_1u)$ has again the form $(1,\ast,-1,-\ast)$, $(\ast,\ast,-\ast,-\ast)$, and $p$ is unchanged. Hence $\sigma_c$ maps $\cC'(\zeta_1,\zeta_2)$ onto itself, by $\tau\mapsto\zeta_2/(\zeta_1\tau)$ and keeping $D_1$, $D_2$. Conjugation maps it onto $\cC'(\bar\zeta_1,\bar\zeta_2)$. If $(\zeta_1,\zeta_2)\ne(1,1)$, then $p_{12}$ or $p_{14}$ is not real, so the curve has no fixed point, and its image $\cC'(\bar\zeta_1,\bar\zeta_2)$ is another curve. For each split this accounts for the six curves of genus $3$ and the four curves $\cC^\pm(\zeta)$ with $\zeta\ne1$. The relabellings commute with $\sigma$.

(c) Let $\zeta_1=\zeta_2=1$. The map $\sigma_c$ acts by $\tau\mapsto1/\tau$ and keeps $D_1D_2$, while $i\tau/(\tau^2-1)$ changes sign. So $\sigma_c$ exchanges $\cC^+(1)$ and $\cC^-(1)$. Conjugation exchanges them as well, so $\sigma$ maps each of them onto itself and acts on $\tau$ by $\tau\mapsto1/\bar\tau$, and a fixed point has $|\tau|=1$. Write $\tau=e^{i\theta}$ with $\theta\notin\pi\Z$. Then
\begin{gather*}
u=\big(1,\ i\tan\tfrac\theta2,\ -1,\ -i\tan\tfrac\theta2\big),\\
D_1^2=\frac1{4\cos^2(\theta/2)},\qquad D_2^2=\frac1{4\sin^2(\theta/2)},\qquad D_1D_2=\pm\frac1{2\sin\theta}.
\end{gather*}
All $p_{kl}$ are real, and one checks directly that these points are fixed. On each of $\cC^\pm(1)$ they form four arcs, one for each sign pattern of $(D_1,D_2)$. At each of them $p_{13}=-D_1/2=-p_{15}/2$.
\end{proof}

The fixed points of Proposition~\ref{prop:real}(c) are rhombi with the light body at the centre and sides of length $2$. On the arcs with $D_1,D_2<0$ the diagonal and side inverse distances are positive, and $p_{k5}<0$ for $k\le4$. Changing $(m_5,p_{k5})$ into $(-m_5,-p_{k5})$ preserves the rows $D_{kl}$ and the terms $m_5p_{k5}^3(z_k-z_5)$ in the equations of bodies $k\le4$. It changes the sign of the right side of the equation of body $5$, which vanishes on these rhombi by their symmetry. This change maps these arcs onto Roberts' continuum of central configurations with the masses $(4,4,4,4,-1)$ \cite{Rob99}, in the normalization of \cite[(2.1)]{Tom26}. The arcs are the continuum of solutions of \cite[(2.1)]{Tom26} with the masses $(4,4,4,4,1)$ that Albouy and Kaloshin obtained from Roberts' continuum, the \emph{modified Roberts continuum} \cite[p.~543 and Remark~8]{AK12}, which Chen and Tong write explicitly \cite[Remark~7.14]{CT26}. The fixed points of $\sigma$ on $\cC_{A'}$ form an infinite set. Therefore the finiteness of the positive normalized central configurations at $A'$ does not follow from the complex equations, even together with the real structure $\sigma$. It requires the signs of the $p_{kl}$, which enter here as $p_{13}p_{15}<0$.

\section{Places of diagram 3 at \texorpdfstring{$(4,4,4,4,1)$}{(4,4,4,4,1)}}\label{sec:d3}

Let $P$ be a singular place of an irreducible curve $C\subseteq Y_{A'}$ with type $\pc h(s;D_1|D_2)$. By \cite[Theorem~3.9]{Tom26} and Lemma~\ref{lem:allcurves}(c), $m_im_j=m_km_l$ for $D_1=\{i,j\}$, $D_2=\{k,l\}$. If $s$ is heavy, one diagonal contains the light body and this fails, since $4\ne16$. So $s=5$, and the type is $\pc h(5;13|24)$, $\pc h(5;12|34)$ or $\pc h(5;14|23)$. The relabellings $(23)$ and $(34)$ fix $A'$ and map the second and the third onto the first.

Let $P$ have type $\pc h(5;13|24)$. We call the pairs $12$, $14$, $23$, $34$ the \emph{sides} and write $k'$ for the body opposite to $k\le4$: $1'=3$, $2'=4$. By \cite[Appendix~C]{Tom26} and Lemma~\ref{lem:allcurves}(c) the exponents after the rotation are $e(u_k)=e(v_k)=-2$, $e(p_{kl})=0$ on the sides and $e(p_{kl})=2$ on the six other pairs. Thus \S\ref{ss:lifting} applies with $f=v_1$, and $e'_{v_1}=-2$. We write $u_k$, $v_k$ for $y_{u_k}$, $y_{v_k}$, with $u_1=v_1=1$, and $k_e$, $q_e$ for $y_{p_e}$ on the sides and on the other pairs. At $A'$ the weighted rows are as follows.
\begin{itemize}
\item Sides $kl$: $k_{kl}^2(u_k-u_l)(v_k-v_l)-T^2$. Diagonals $13$, $24$: $q_{kl}^2(u_k-u_l)(v_k-v_l)-1$. Pairs $k5$: $q_{k5}^2u_kv_k-1$.
\item $Z_k=Z^0_k+T^3Z^3_k$ with $Z^0_k=u_k-\sum_{l:\,kl\text{ a side}}4k_{kl}^3(u_k-u_l)$ and $Z^3_k=-\big(4q_{kk'}^3(u_k-u_{k'})+q_{k5}^3u_k+\Gamma\big)$, where $\Gamma=4\sum_{l\le4}q_{l5}^3u_l$.
\item $W_k$: the same with $v$ in place of $u$.
\end{itemize}
So $G=G_0+T^2G_2+T^3G_3$, where $G_2$ is $-1$ on the side rows and $0$ on the other rows. By \cite[Appendix~C]{Tom26} and Lemma~\ref{lem:allcurves}(c) the leading solutions are as follows. In \emph{case~A}, $u=(1,-1,-1,1)$ and $v=(1,1,-1,-1)$; in \emph{case~B}, $u$ and $v$ are exchanged. In both cases $k_e^3=\frac18$ on the four sides, $q_{13}^2=\frac14$, $q_{24}^2=-\frac14$, $q_{15}^2=q_{35}^2=1$ and $q_{25}^2=q_{45}^2=-1$, and every choice of the roots occurs. There are therefore $3^4\cdot2^6=5184$ leading solutions in each case. In both cases $u_{k'}=-u_k$ and $v_{k'}=-v_k$. The matrix $J_0$ has rank $16$, and in case~A its left kernel is spanned by $\lambda_Z=-Z_1-Z_2+Z_3+Z_4$ and $\lambda_W=W_1-W_2-W_3+W_4$, where a row stands for the corresponding unit vector. Moreover $\lambda_Z\cdot G_3=O/16$ and $\lambda_W\cdot G_3=-O/16$ at the leading solution, where
\[
O=16\,(4q_{13}+4q_{24}+q_{15}+q_{25}+q_{35}+q_{45}) .
\]

The relabelling $(24)$ and the colour exchange $\sigma_c$ map places of type $\pc h(5;13|24)$ at $A'$ to places of the same type. On branches they act by permuting coordinates: $(24)$ by $u_k\mapsto u_{\sigma(k)}$, $v_k\mapsto v_{\sigma(k)}$, $p_{kl}\mapsto p_{\sigma(k)\sigma(l)}$ with $\sigma=(24)$, and $\sigma_c$ by exchanging $u$ and $v$ (as $u_1=v_1=1$). Both map branches to branches. The colour exchange exchanges the two cases, and $(24)$ followed by $\sigma_c$ maps case~A to case~A.

The following condition mirrors the relations among the $p_{kl}$ in the definition of $\Lambda(\zeta_1,\zeta_2)$. A leading solution is \emph{balanced} if $k_{12}=k_{34}$, $k_{14}=k_{23}$, $q_{15}=q_{35}=-2q_{13}$ and $q_{25}=q_{45}=-2q_{24}$. There are $36$ balanced leading solutions in each case.

\begin{lemma}\label{lem:d3a}
Let $y$ be a branch for the type $\pc h(5;13|24)$ at $A'$. Then $y(0)$ is balanced.
\end{lemma}

\begin{proof}
Since $\sigma_c$ exchanges the cases and preserves balance, we may assume that $y_0=y(0)$ is in case~A. We show that the obstruction at order~$3$ vanishes only if $q_{15}=q_{35}=-2q_{13}$ and $q_{25}=q_{45}=-2q_{24}$, and that the even part of the expansion then forces $k_{12}=k_{34}$ and $k_{14}=k_{23}$ at $y_0$. By Lemma~\ref{lem:lift}, $y=\sum_ny_nT^n$ is a power series in $T$ and $\lambda\cdot\beta_n=0$ for all $n$ and all $\lambda$ in the left kernel of $J_0$.

\emph{Orders $1$ to $3$.} Since $G$ has no term in $T$, $\beta_1=0$ and $y_1=0$. Then $\beta_3=G_3(y_0)$, because $G_0(y_0+y_2T^2+\dots)$ and $T^2G_2$ contribute only even powers up to $T^3$. Hence $0=\lambda_Z\cdot\beta_3=O/16$. The numbers $q_{13}$, $q_{15}$, $q_{35}$ are real and $q_{24}$, $q_{25}$, $q_{45}$ are imaginary, with $|4q_{13}|=|q_{15}|+|q_{35}|$ and $|4q_{24}|=|q_{25}|+|q_{45}|$. Therefore $O=0$ if and only if
\begin{equation}\label{eq:O0}
q_{15}=q_{35}=-2q_{13},\qquad q_{25}=q_{45}=-2q_{24}.
\end{equation}
Then $\Gamma(y_0)=4\big(q_{15}^3(u_1+u_3)+q_{25}^3(u_2+u_4)\big)=0$ and $Z^3_k(y_0)=-u_k(8q_{kk'}^3+q_{k5}^3)=0$, and likewise $W^3_k(y_0)=0$. So $\beta_3=0$ and $y_3=0$.

\emph{Parity.} Since $y_1=y_3=0$, we can write $y=Y(S)+T^5\Omega(S)$ with $S=T^2$ and power series $Y$, $\Omega$. We write $U$, $V$, $K$ for the parts of $Y$ in $u$, $v$ and the sides, and $\Delta U_{kl}=U_k-U_l$, $\Delta V_{kl}=V_k-V_l$. For a polynomial $F$, the even part of $F(y)$ in $T$ is $F(Y)+O(S^5)$, and the even part of $T^3Z^3_k(y)$ is $O(S^4)$. The side rows, $Z^0$ and $W^0$ are polynomials in $u$, $v$, $k$ and $T^2$. Taking even parts of $G(T,y)=0$ we obtain
\begin{equation}\label{eq:even}
K_{kl}^2\,\Delta U_{kl}\,\Delta V_{kl}\equiv S\pmod{S^5}\ \ \text{on the sides},\qquad Z^0(U,K)\equiv W^0(V,K)\equiv0\pmod{S^4}.
\end{equation}

\emph{The Laplacian.} The rows $Z^0$ and $W^0$ are linear in $U$ and $V$, with coefficients from the sides. Put $s_e=4K_e^3$ and $a=s_{12}$, $b=s_{23}$, $c=s_{34}$, $d=s_{41}$. Let $\mathcal L$ be the weighted Laplacian of the cycle $1234$, $(\mathcal Lx)_k=\sum_{kl\text{ a side}}s_{kl}(x_k-x_l)$, so that $Z^0=(I-\mathcal L)U$ and $W^0=(I-\mathcal L)V$. In the orthonormal basis
\[
e_0=\tfrac12(1,1,1,1),\quad e_1=\tfrac12(1,-1,-1,1),\quad e_2=\tfrac12(1,1,-1,-1),\quad e_3=\tfrac12(1,-1,1,-1)
\]
write $x=\sum_iX_ie_i$ and $\bar X=(X_1,X_2,X_3)$. We write $\hat U_i$, $\hat V_i$ for the coefficients of $U$, $V$ in this basis, and $\hat U=(\hat U_1,\hat U_2,\hat U_3)$, $\hat V=(\hat V_1,\hat V_2,\hat V_3)$. Then $\mathcal Le_0=0$, the side differences are $x_1-x_2=X_1+X_3$, $x_2-x_3=X_2-X_3$, $x_3-x_4=X_3-X_1$ and $x_4-x_1=-X_2-X_3$, and on $e_0^\perp$ the matrix of $\mathcal L$ is
\[
M=\begin{pmatrix}a+c&0&a-c\\0&b+d&d-b\\a-c&d-b&a+b+c+d\end{pmatrix}.
\]
By \eqref{eq:even}, $N\hat U\equiv N\hat V\equiv0\pmod{S^4}$, where $N=M-I$. At $S=0$ we have $s_e=\frac12$, so $M(0)=\mathrm{diag}(1,1,2)$, $\hat U(0)=(2,0,0)$ and $\hat V(0)=(0,2,0)$. Let $\varepsilon_3=(0,0,1)$ and $n=N\varepsilon_3=(a-c,\ d-b,\ a+b+c+d-1)$, so that $n_3(0)=1$. The matrix $P=[\hat U\ \hat V\ \varepsilon_3]$ is invertible over $\C[[S]]$, since $\det P(0)=4$. From $NP\equiv[0\ 0\ n]$ we get $N\equiv n\,r^{\mathsf T}$, with $r^{\mathsf T}$ the last row of $P^{-1}$. Since $N$ is symmetric and $n_3$ is a unit, comparing the last rows shows that $r\equiv n/n_3$. Hence
\begin{equation}\label{eq:rank1}
N\equiv\frac{nn^{\mathsf T}}{n_3}\pmod{S^4},\qquad n\cdot\hat U\equiv n\cdot\hat V\equiv0\pmod{S^4}.
\end{equation}
The entries $(1,1)$, $(1,2)$ and $(2,2)$ of \eqref{eq:rank1} are
\begin{gather*}
\text{(R1)}\ (a+c-1)(a+b+c+d-1)\equiv(a-c)^2,\qquad\text{(R2)}\ (a-c)(d-b)\equiv0,\\
\text{(R3)}\ (b+d-1)(a+b+c+d-1)\equiv(d-b)^2 .
\end{gather*}

\emph{Order $S$.} For a series $F$ write $F=\sum_jF^{(j)}S^j$, and let $\kappa_e=K_e(0)$, so that $\kappa_e^3=\frac18$. At $S=0$, $\Delta U_{12}=2$, $\Delta U_{34}=-2$, $\Delta V_{23}=2$, $\Delta V_{41}=-2$, and $\Delta V_{12}=\Delta V_{34}=\Delta U_{23}=\Delta U_{41}=0$. The order-$S$ part of the side rows in \eqref{eq:even} yields
\[
\Delta V_{12}^{(1)}=\frac1{2\kappa_{12}^2},\qquad\Delta V_{34}^{(1)}=-\frac1{2\kappa_{34}^2},\qquad\Delta U_{23}^{(1)}=\frac1{2\kappa_{23}^2},\qquad\Delta U_{41}^{(1)}=-\frac1{2\kappa_{14}^2}.
\]
At order $S$, (R1) and (R3) give $c^{(1)}=-a^{(1)}$ and $b^{(1)}=-d^{(1)}$, and then $n\cdot\hat U$ and $n\cdot\hat V$ yield $\hat U_3^{(1)}=-4a^{(1)}$ and $\hat V_3^{(1)}=-4d^{(1)}$. Since $\Delta U_{23}+\Delta U_{41}=-2\hat U_3$ and $\Delta V_{12}+\Delta V_{34}=2\hat V_3$,
\[
a^{(1)}=\frac{\kappa_{14}^2-\kappa_{23}^2}{16\,\kappa_{14}^2\kappa_{23}^2},\qquad d^{(1)}=\frac{\kappa_{12}^2-\kappa_{34}^2}{16\,\kappa_{12}^2\kappa_{34}^2}.
\]
(R2) at order $S^2$ gives $4a^{(1)}d^{(1)}=0$. Since $\kappa_e=1/(8\kappa_e^2)$, $a^{(1)}=0$ if and only if $\kappa_{14}=\kappa_{23}$, and $d^{(1)}=0$ if and only if $\kappa_{12}=\kappa_{34}$.

\emph{The equality $\kappa_{12}=\kappa_{34}$ forces $\kappa_{14}=\kappa_{23}$.} Suppose that $\kappa_{12}=\kappa_{34}=\kappa$ and $a^{(1)}\ne0$. Then $d^{(1)}=b^{(1)}=0$. Since $a-c=2a^{(1)}S+O(S^2)$ is $S$ times a unit, (R2) gives $d-b\equiv0\pmod{S^3}$. From $\Delta V_{12}=\hat V_1+\hat V_3$ and $\Delta V_{34}=\hat V_3-\hat V_1$ we get $\hat V_1^{(1)}=1/(2\kappa^2)$ and $\hat V_3^{(1)}=0$. At order $S^2$, $n\cdot\hat V\equiv0$ reads $n_1^{(1)}\hat V_1^{(1)}+\hat V_3^{(2)}=0$, since $n_2=O(S^3)$, $n_3^{(1)}=0$ and $\hat V_1(0)=\hat V_3(0)=\hat V_3^{(1)}=0$. Hence $\hat V_3^{(2)}=-a^{(1)}/\kappa^2$. At order $S^2$ the side rows $12$ and $34$ yield
\[
\Delta V_{12}^{(2)}=-\frac{\Delta U_{12}^{(1)}}{4\kappa^2}-\frac{K_{12}^{(1)}}{\kappa^3},\qquad\Delta V_{34}^{(2)}=-\frac{\Delta U_{34}^{(1)}}{4\kappa^2}+\frac{K_{34}^{(1)}}{\kappa^3}.
\]
We add the two, using $\Delta V_{12}+\Delta V_{34}=2\hat V_3$, $\Delta U_{12}+\Delta U_{34}=2\hat U_3$ and $\hat U_3^{(1)}=-4a^{(1)}$, and obtain $K_{12}^{(1)}-K_{34}^{(1)}=4\kappa a^{(1)}$. Hence the coefficient of $S$ in $a-c=4(K_{12}^3-K_{34}^3)$ is $12\kappa^2(K_{12}^{(1)}-K_{34}^{(1)})=48\kappa^3a^{(1)}=6a^{(1)}$. But it is $2a^{(1)}$ by the order-$S$ step. Thus $a^{(1)}=0$, a contradiction.

\emph{Conclusion.} The relabelling $(24)$ followed by $\sigma_c$ fixes case~A and the conditions $u_1=v_1=1$, and it exchanges $\kappa_{12}\leftrightarrow\kappa_{14}$ and $\kappa_{34}\leftrightarrow\kappa_{23}$. Applied to its image, the previous step shows that $\kappa_{14}=\kappa_{23}$ forces $\kappa_{12}=\kappa_{34}$. By the order-$S$ step one of the two equalities holds, so both hold. Together with \eqref{eq:O0}, $y_0$ is balanced.
\end{proof}

\subsection{The branches of the curves}\label{ss:branches}
For $\gamma=(\zeta_1,\zeta_2,\varepsilon_1,\varepsilon_2)$, with cube roots of unity $\zeta_1$, $\zeta_2$ and signs $\varepsilon_1$, $\varepsilon_2$, let $Y_\gamma(t)$ be the point with the coordinates
\begin{gather*}
u=\Big(1,\ \frac{t-1}{t+1},\ -1,\ -\frac{t-1}{t+1}\Big),\qquad v=(1,\ \varrho,\ -1,\ -\varrho),\qquad\varrho=\frac{\zeta_2-\zeta_1t}{\zeta_2+\zeta_1t},\\
k_{12}=k_{34}=\frac{\zeta_1}2,\quad k_{14}=k_{23}=\frac{\zeta_2}2,\\
q_{15}=q_{35}=\varepsilon_1,\quad q_{13}=-\frac{\varepsilon_1}2,\quad q_{25}=q_{45}=\varepsilon_2g,\quad q_{24}=-\frac{\varepsilon_2g}2,
\end{gather*}
which depends on $t$ and on a further unknown $g$. Let $\Phi(T,y)=(y_u,\ T^{-2}y_v,\ k,\ Tq)$: the point with $u=y_u$, $v=T^{-2}y_v$, $p_e=k_e$ on the sides and $p_e=Tq_e$ on the other pairs. It is the rotation by $T$ of the point with the coordinates $T^{w_q}y_q$, so $G(T,y)=0$ if and only if $\Phi(T,y)\in X_{A'}$. If $T^2=h_1(t)$ and $g^2=h_2(t)/h_1(t)$, then $\Phi(T,Y_\gamma(t))$ is the point of $\cC'(\zeta_1,\zeta_2)$ with $\tau=t$, $D_1=T\varepsilon_1$ and $D_2=T\varepsilon_2g$, by Theorem~\ref{thm:36}(a), and so $G(T,Y_\gamma(t))=0$.

Since $h_1(0)=0$ and $h_1'(0)=1/\zeta_2$, the equation $S=h_1(t)$ has a convergent inverse $t(S)=\zeta_2S+O(S^2)$ near $0$. Since $h_2/h_1=-1$ at $t=0$, there is a convergent branch $g(S)$ of $\sqrt{h_2(t(S))/h_1(t(S))}$ with $g(0)=i$. Let $\tilde Y_\gamma(S)$ be $Y_\gamma(t(S))$ with this $g$. Then $\tilde Y_\gamma(T^2)$ is a convergent power series in $T$ with $G(T,\tilde Y_\gamma(T^2))\equiv0$ and $u_1=v_1=1$. Its value at $T=0$ is the case~A leading solution with $k_{12}=k_{34}=\zeta_1/2$, $k_{14}=k_{23}=\zeta_2/2$, $q_{13}=-\varepsilon_1/2$ and $q_{24}=-i\varepsilon_2/2$. The map $\gamma\mapsto\tilde Y_\gamma(0)$ is therefore a bijection onto the $36$ balanced leading solutions of case~A.

\begin{lemma}\label{lem:d3b}
Let $y$ be a branch for the type $\pc h(5;13|24)$ at $A'$. In case~A, $y(\xi)=\tilde Y_\gamma(\xi^{2L})$ for the $\gamma$ with $\tilde Y_\gamma(0)=y(0)$. In case~B, $y(\xi)$ is the image of such a series under $\sigma_c$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:d3a}, $y(0)$ is balanced, so in case~A it is $\tilde Y_\gamma(0)$ for a unique $\gamma$. Both $y$ and $\tilde Y_\gamma(T^2)$ are branches with this leading term, so they agree by Lemma~\ref{lem:lift}. Case~B follows by $\sigma_c$, which maps branches to branches and case~B to case~A.
\end{proof}

Counterparts of Lemmas~\ref{lem:d3a} and~\ref{lem:d3b} for germs at positive masses are in \cite[\S7]{CT26}.

\begin{corollary}\label{cor:d3}
Let $C\subseteq Y_A$, $A=(1,4,4,4,4)$, be an irreducible curve with a singular place of diagram $3$. Then $C$ is one of the $36$ curves of $\cC_A$. Conversely, each of the $36$ curves has singular places of diagram $3$.
\end{corollary}

\begin{proof}
We transport $C$ to $Y_{A'}$ by the exchange of bodies $1$ and $5$, and, by the beginning of this section and the relabellings $(23)$ and $(34)$, we may assume that the place $P$ has type $\pc h(5;13|24)$. Let $y$ be a branch at $P$ as in Lemma~\ref{lem:branch}. The point of $C$ near $P$ has $u_1=1$, so it is $\Phi(\xi^L,y(\xi))$. In case~A, Lemma~\ref{lem:d3b} and \S\ref{ss:branches} show that this point lies in $\Lambda(\zeta_1,\zeta_2)$ over $\C((\xi))$. In case~B the same holds, since $\sigma_c\circ\Phi=\Phi\circ\sigma_c$ on branches with $u_1=v_1=1$ and $\sigma_c$ maps $\Lambda(\zeta_1,\zeta_2)$ onto itself (proof of Proposition~\ref{prop:real}(b)). Consequently the affine linear functions that define $\Lambda(\zeta_1,\zeta_2)$ vanish on the expansion of the coordinates of $C$ at $P$. As the change of parameter is an embedding of fields of Laurent series, they vanish near $P$, hence on $C$. Therefore $C\subseteq\cC'(\zeta_1,\zeta_2)$. By Theorem~\ref{thm:36}, $C$ is one of its components.

Conversely, on the curves of Theorem~\ref{thm:36} the side values are constant, $p_{13}$, $p_{15}$, $p_{35}$ are multiples of $D_1$, and $p_{24}$, $p_{25}$, $p_{45}$ are multiples of $D_2$. At a place over $\tau=0$ or $\tau=\infty$, $D_1$ and $D_2$ vanish to the first order in a local parameter, by the orders of $h_1$ and $h_2$. The vector $(-\val\,p_{kl})_{k<l}$ is therefore $-1$ on the diagonals and the pairs $k5$ and $0$ on the sides, a positive multiple of $\pc h(5;13|24)$. It is not zero, so the place is singular \cite[\S2.4]{Tom26}. By Lemma~\ref{lem:allcurves}(b) and \cite[Table~1]{Tom26}, the only types without a positive coordinate are the points $\pc a_1(T)$, $\pc h(s;D_1|D_2)$ and $\pc v(s;A|B)$ of diagrams $2$, $3$ and $6$, and their zero coordinates form a triangle and a disjoint pair, a cycle of four pairs, and two triangles. So the place has diagram $3$.
\end{proof}

At the places over $\tau=-1$ and $\tau=-\zeta_2/\zeta_1$, $D_1$ has a simple pole and $D_2$ is a unit, so the triangle $135$ collapses. Over $\tau=1$ and $\tau=\zeta_2/\zeta_1$ the triangle $245$ collapses. The balancing condition \eqref{eq:bal} holds on each curve as an identity among these three vectors.

\section{Places of diagram 6 on the rays through \texorpdfstring{$(1,1,4,4,4)$}{(1,1,4,4,4)}}\label{sec:d6}

\begin{theorem}\label{thm:d6B}
Let $m$ be a positive multiple of a permutation of $(1,1,4,4,4)$. No singular place of an irreducible curve $C\subseteq Y_m$ has diagram $6$ with a heavy centre and the two light bodies in one wing.
\end{theorem}

The statement of \cite[Theorem~9.10]{CT26} covers all positive masses and labellings.

By scaling and relabelling (\S\ref{ss:slice}) we may take $m=B'=(4,4,1,1,4)$, with centre $5$ and wings $\{1,2,5\}$ and $\{3,4,5\}$. After the colour exchange $\sigma_c$ if necessary, $12$, $15$, $25$ are $z$-edges and $34$, $35$, $45$ are $w$-edges. The type is $\pc v(5;125|345)$: $x=0$ on the six edges and $x=-2$ on the four cross pairs $13$, $14$, $23$, $24$ \cite[Table~1]{Tom26}. By (O3) and (O6), $(\zeta,\omega)$ is $(-2,2)$ on the $z$-edges, $(2,-2)$ on the $w$-edges and $(-2,-2)$ on the cross pairs. Hence the weights of \S\ref{ss:lifting} are $w(u)=(-1,-1,1,1)$, $w(v)=(1,1,-1,-1)$, $w(p_{kl})=0$ on the edges and $w(p_{kl})=1$ on the cross pairs. We take $f=v_3$, with $e'_{v_3}=-2$. We write $u_k$, $v_k$, $p_{kl}$ for the coordinates of $y$, with $u_1=v_3=1$, and $q_{kl}$ for $y_{p_{kl}}$ on the cross pairs.

\subsection{The rows}\label{ss:d6rows}
We have $G=G^0+T^2G^2+T^3G^3+T^4G^4+T^5G^5$, where $T^4$ occurs only in the cross rows $D_{kl}$. We write $X^j$ for the coefficient of $T^j$ in a row $X$, and coefficients not listed are $0$. The edge rows are
\begin{gather*}
D_{12}=p_{12}^2(1-u_2)(v_1-v_2)-1,\quad D_{15}=p_{15}^2v_1-1,\quad D_{25}=p_{25}^2u_2v_2-1,\\
D_{34}=p_{34}^2(u_3-u_4)(1-v_4)-1,\quad D_{35}=p_{35}^2u_3-1,\quad D_{45}=p_{45}^2u_4v_4-1,
\end{gather*}
and the cross rows are
\begin{align*}
D_{13}&=-q_{13}^2-1+T^2q_{13}^2(u_3+v_1)-T^4q_{13}^2u_3v_1,\\
D_{14}&=-q_{14}^2v_4-1+T^2q_{14}^2(u_4v_4+v_1)-T^4q_{14}^2u_4v_1,\\
D_{23}&=-q_{23}^2u_2-1+T^2q_{23}^2(u_2v_2+u_3)-T^4q_{23}^2u_3v_2,\\
D_{24}&=-q_{24}^2u_2v_4-1+T^2q_{24}^2(u_2v_2+u_4v_4)-T^4q_{24}^2u_4v_2.
\end{align*}
The rows $Z_k$ are
\begin{align*}
Z_1^0&=1-4(1-u_2)p_{12}^3-8p_{15}^3-4u_2p_{25}^3, & Z_1^2&=-(u_3p_{35}^3+u_4p_{45}^3),\\
Z_1^3&=-(q_{13}^3+q_{14}^3), & Z_1^5&=u_3q_{13}^3+u_4q_{14}^3,\\
Z_2^0&=u_2+4(1-u_2)p_{12}^3-4p_{15}^3-8u_2p_{25}^3, & Z_2^2&=Z_1^2,\\
Z_2^3&=-u_2(q_{23}^3+q_{24}^3), & Z_2^5&=u_3q_{23}^3+u_4q_{24}^3,
\end{align*}
\begin{gather*}
Z_3^0=Z_4^0=-4(p_{15}^3+u_2p_{25}^3),\\
Z_3^2=u_3-(u_3-u_4)p_{34}^3-5u_3p_{35}^3-u_4p_{45}^3,\quad Z_3^3=4(q_{13}^3+u_2q_{23}^3),\quad Z_3^5=-4u_3(q_{13}^3+q_{23}^3),\\
Z_4^2=u_4+(u_3-u_4)p_{34}^3-u_3p_{35}^3-5u_4p_{45}^3,\quad Z_4^3=4(q_{14}^3+u_2q_{24}^3),\quad Z_4^5=-4u_4(q_{14}^3+q_{24}^3),
\end{gather*}
and the rows $W_k$ are
\begin{gather*}
W_1^0=W_2^0=-(p_{35}^3+v_4p_{45}^3),\\
W_1^2=v_1-4(v_1-v_2)p_{12}^3-8v_1p_{15}^3-4v_2p_{25}^3,\quad W_1^3=q_{13}^3+v_4q_{14}^3,\quad W_1^5=-v_1(q_{13}^3+q_{14}^3),\\
W_2^2=v_2+4(v_1-v_2)p_{12}^3-4v_1p_{15}^3-8v_2p_{25}^3,\quad W_2^3=q_{23}^3+v_4q_{24}^3,\quad W_2^5=-v_2(q_{23}^3+q_{24}^3),
\end{gather*}
\begin{align*}
W_3^0&=1-(1-v_4)p_{34}^3-5p_{35}^3-v_4p_{45}^3, & W_3^2&=-4(v_1p_{15}^3+v_2p_{25}^3),\\
W_3^3&=-4(q_{13}^3+q_{23}^3), & W_3^5&=4(v_1q_{13}^3+v_2q_{23}^3),\\
W_4^0&=v_4+(1-v_4)p_{34}^3-p_{35}^3-5v_4p_{45}^3, & W_4^2&=W_3^2,\\
W_4^3&=-4v_4(q_{14}^3+q_{24}^3), & W_4^5&=4(v_1q_{14}^3+v_2q_{24}^3).
\end{align*}
Expanding these expressions, we obtain the following identities.
\begin{enumerate}[label=(I\arabic*),start=0]
\item $Z_4^0\equiv Z_3^0$ and $W_2^0\equiv W_1^0$.
\item $Z_1^0+Z_2^0-3Z_3^0=1+u_2$ and $W_3^0+W_4^0-6W_1^0=1+v_4$.
\item With $A=u_3-u_4$, $K_2=Ap_{34}^3-4u_4p_{45}^3$, $B=v_1-v_2$ and $K_1=4Bp_{12}^3-4v_2p_{25}^3$,
\begin{align*}
\Phi&:=Z_4^2-Z_3^2=A(W_1^0-W_3^0)-4u_4W_1^0+K_2(1+v_4),\\
\Psi&:=W_2^2-W_1^2=B(Z_3^0-Z_1^0)-v_2Z_3^0+K_1(1+u_2).
\end{align*}
\item The rows $Z_k^0$, $D_{12}$, $D_{15}$, $D_{25}$ involve only $u_2$, $v_1$, $v_2$, $p_{12}$, $p_{15}$, $p_{25}$ (\emph{wing~1}), and the rows $W_k^0$, $D_{34}$, $D_{35}$, $D_{45}$ only $u_3$, $u_4$, $v_4$, $p_{34}$, $p_{35}$, $p_{45}$ (\emph{wing~2}). The parts $Z_k^2$, hence $\Phi$, involve only the unknowns of wing~2, and the parts $W_k^2$, hence $\Psi$, only those of wing~1.
\end{enumerate}

\subsection{Leading solutions, rank and kernel}\label{ss:d6lead}
By (I0) and (I3), $G^0=0$ splits into three blocks. In wing~1, (I1) gives $u_2=-1$. Then $Z_3^0=0$ forces $p_{25}=\varepsilon_1p_{15}$ with $\varepsilon_1^3=1$, and we put $g_1=p_{15}$. The rows $D_{15}$ and $D_{25}$ determine $v_1=g_1^{-2}$ and $v_2=-\varepsilon_1g_1^{-2}$. With $h_1=p_{12}/g_1$, the row $D_{12}$ yields $h_1^2=1/(2(1+\varepsilon_1))$. Then $Z_1^0=1-g_1^3(4+8h_1^3)$, so $g_1^3(4+8h_1^3)=1$, and $Z_2^0=0$ follows from (I1). In wing~2, in the same way, $v_4=-1$, $p_{45}=\varepsilon_2g_2$ with $g_2=p_{35}$ and $\varepsilon_2^3=1$, $u_3=g_2^{-2}$, $u_4=-\varepsilon_2g_2^{-2}$, $p_{34}=h_2g_2$ with $h_2^2=1/(2(1+\varepsilon_2))$, and $g_2^3(4+2h_2^3)=1$. The cross rows force $q_{13}^2=q_{24}^2=-1$ and $q_{14}^2=q_{23}^2=1$.

If $\varepsilon=1$, then $h=\pm\frac12$. If $\varepsilon\ne1$, then $1+\varepsilon=-\varepsilon^2$, $h^2=-\varepsilon/2$ and $h^3=\pm\frac{i}{2\sqrt2}$. So $4+8h_1^3\in\{4\pm1,\ 4\pm2\sqrt2\,i\}$ and $4+2h_2^3\in\{4\pm\frac14,\ 4\pm\frac{i}{\sqrt2}\}$ are nonzero, each wing has $3\cdot2\cdot3=18$ solutions $(\varepsilon,h,g)$, and there are $18\cdot18\cdot16=5184$ leading solutions.

\emph{Rank.} In wing~1 we use the unknowns $(x,e,X_1,X_2,h,g)$ with $u_2=x$, $p_{15}=g$, $p_{25}=eg$, $p_{12}=hg$, $v_1=X_1/g^2$ and $v_2=X_2/g^2$, and the functions
\begin{gather*}
1+x,\quad 1+xe^3=Z_3^0/(-4g^3),\quad X_1-1=D_{15},\\
e^2xX_2-1=D_{25},\quad h^2(1-x)(X_1-X_2)-1=D_{12},\quad Z_1^0 .
\end{gather*}
At a leading solution their Jacobian matrix is lower triangular with the diagonal entries $1$, $-3e^2$, $1$, $-e^2$, $2/h$ and $-3/g$, by $4h(1+\varepsilon)=2/h$ and $-3g^2(4+8h^3)=-3/g$. These functions come from $(Z_1^0,Z_2^0,Z_3^0)$ by a row operation of determinant~$1$ and the unit factor $-1/(4g^3)$. Wing~2 is the same, with $(v_4,e,U_3,U_4,h,g)$, $u_3=U_3/g^2$, $u_4=U_4/g^2$, and the functions $W_3^0+W_4^0-6W_1^0$, $W_1^0/(-g^3)$, $D_{35}$, $D_{45}$, $D_{34}$, $W_3^0$. The cross rows $D_{13}^0$, $D_{14}^0$, $D_{23}^0$, $D_{24}^0$ involve the cross unknowns, $u_2$ and $v_4$ only, with the diagonal entries $-2q_{13}$, $-2q_{14}v_4$, $-2q_{23}u_2$, $-2q_{24}u_2v_4$. So, for the set $R$ of all rows except $Z_4$ and $W_2$, the matrix $J_0[R]$ is block lower triangular with invertible diagonal blocks, and $\rank J_0=16$.

\emph{Kernel.} By (I0), $J_0[Z_4]=J_0[Z_3]$ and $J_0[W_2]=J_0[W_1]$, so the left kernel of $J_0$ is spanned by $\lambda_1=Z_4-Z_3$ and $\lambda_2=W_2-W_1$. Since $Z_3,W_1\in R$, $\eta_{R,n}=(\lambda_1\cdot\beta_n,\lambda_2\cdot\beta_n)$. As $Z_4^0-Z_3^0\equiv0$, with $Y=\sum_{k<n}y_kT^k$, $\Theta=Z_4^3-Z_3^3$ and $\Xi=Z_4^5-Z_3^5$,
\begin{equation}\label{eq:lam1}
\lambda_1\cdot\beta_n=[T^{n-2}]\,\Phi(Y)+[T^{n-3}]\,\Theta(Y)+[T^{n-5}]\,\Xi(Y),
\end{equation}
and $\lambda_2\cdot\beta_n$ is the same with $\Psi$, $\Theta_W=W_2^3-W_1^3$ and $\Xi_W=W_2^5-W_1^5$.

\subsection{The obstruction}\label{ss:d6obs}
We show that at every leading solution some $\eta_{R,n}$ with $n\le6$ is nonzero, so that by Lemma~\ref{lem:lift} no branch starts there. Let $y_0$ be a leading solution and $y_1,y_2,\dots$ as in \S\ref{ss:lifting}. Since $G$ has no term in $T$, $y_1=0$. By (I2), $\eta_{R,2}=(\Phi(y_0),\Psi(y_0))=0$, as $W_1^0$, $W_3^0$, $Z_1^0$, $Z_3^0$, $1+v_4$ and $1+u_2$ vanish at $y_0$.

\emph{Multipliers.} By (I1) and (I2), $\Phi=a_{W_1}W_1^0+a_{W_3}W_3^0+a_{W_4}W_4^0$ as functions, with $a_{W_1}=A-4u_4-6K_2$, $a_{W_3}=-A+K_2$ and $a_{W_4}=K_2$. At $y_0$, using $1/g_2^2=g_2(4+2h_2^3)$,
\[
a_{W_1}=4g_2(1-\varepsilon_2)(1-h_2^3),\qquad a_{W_3}+a_{W_4}=4g_2(\varepsilon_2-1).
\]
Likewise $\Psi=b_{Z_1}Z_1^0+b_{Z_2}Z_2^0+b_{Z_3}Z_3^0$, and at $y_0$
\[
b_{Z_3}=4g_1(1-\varepsilon_1)(1-h_1^3),\qquad b_{Z_1}+b_{Z_2}=4g_1(\varepsilon_1-1).
\]
Since the $W_j^0$ vanish at $y_0$ and $W_1,W_3,W_4\in R$, $\nabla\Phi\cdot y_n=-\sum_ja_{W_j}\beta_n[W_j]$, and likewise $\nabla\Psi\cdot y_n=-\sum_jb_{Z_j}\beta_n[Z_j]$.

\emph{The vector $\beta_2=G^2(y_0)$.} Its entries are $\beta_2[W_1]=\beta_2[W_2]=-4g_1(1-\varepsilon_1)(1-h_1^3)$, $\beta_2[W_3]=\beta_2[W_4]=-4g_1(1-\varepsilon_1)$, $\beta_2[Z_1]=\beta_2[Z_2]=-g_2(1-\varepsilon_2)$, $\beta_2[Z_3]=\beta_2[Z_4]=-g_2(1-\varepsilon_2)(1-h_2^3)$, $\beta_2[D_{13}]=-(u_3+v_1)$, $\beta_2[D_{14}]=v_1-u_4$, $\beta_2[D_{23}]=u_3-v_2$, $\beta_2[D_{24}]=v_2+u_4$, and $0$ on the edge rows.

\emph{Order $3$.} $\eta_{R,3}=(\Theta(y_0),\Theta_W(y_0))$. As $q_{13}^3=-q_{13}$, $q_{14}^3=q_{14}$, $q_{23}^3=q_{23}$, $q_{24}^3=-q_{24}$ and $u_2=v_4=-1$,
\[
\eta_{R,3}=\Sigma\,(4,1),\qquad\Sigma=q_{13}+q_{14}+q_{23}+q_{24}.
\]
Since $q_{13},q_{24}\in\{\pm i\}$ and $q_{14},q_{23}\in\{\pm1\}$, $\Sigma=0$ if and only if $q_{23}=-q_{14}$ and $q_{24}=-q_{13}$.

\emph{Order $4$} ($\Sigma=0$). Here $\eta_{R,4}=(\nabla\Phi\cdot y_2,\nabla\Psi\cdot y_2)=c\,(4,1)$ with
\[
c=-4g_1g_2(1-\varepsilon_1)(1-\varepsilon_2)\big[h_1^3+h_2^3-h_1^3h_2^3\big].
\]
If $\varepsilon_1,\varepsilon_2\ne1$, then $h_j^3=s_j\frac{i}{2\sqrt2}$ with $s_j=\pm1$, and the bracket is $\frac{i(s_1+s_2)}{2\sqrt2}+\frac{s_1s_2}8\ne0$.

\emph{Order $5$} ($\Sigma=0$, exactly one $\varepsilon_j=1$). Write $a=q_{13}\in\{\pm i\}$ and $b=q_{14}\in\{\pm1\}$, so that $q_{23}=-b$, $q_{24}=-a$ and $a\pm b\ne0$.
\begin{itemize}
\item $\beta_3=G^3(y_0)$ is $(a-b)(1,1,-4,-4)$ on the rows $Z_k$, $-(a+b)(1,1,-4,-4)$ on the rows $W_k$, and $0$ on the rows $D_{kl}$.
\item By (I1), $y_{2,u_2}=g_2(1-\varepsilon_2)(3h_2^3-1)$, $y_{2,v_4}=8g_1(1-\varepsilon_1)(3h_1^3-2)$, $y_{3,u_2}=-14(a-b)$ and $y_{3,v_4}=-14(a+b)$.
\item $\nabla\Phi\cdot y_3=4P$ with $P=(a+b)g_2(1-\varepsilon_2)(5-h_2^3)$, and $\nabla\Psi\cdot y_3=4Q$ with $Q=(a-b)g_1(1-\varepsilon_1)(5-4h_1^3)$.
\item At $y_0$, $\nabla\Theta=12(e_{q_{13}}+e_{q_{14}}+e_{q_{23}}+e_{q_{24}})+4(a+b)e_{u_2}$ and $\nabla\Theta_W=3(e_{q_{13}}+e_{q_{14}}+e_{q_{23}}+e_{q_{24}})+(a-b)e_{v_4}$, where $e_q$ is the unit vector of the coordinate $q$. Moreover $\Xi(y_0)=-4(a+b)U$ and $\Xi_W(y_0)=-(a-b)V$, where $U=u_3+u_4=(1-\varepsilon_2)g_2(4+2h_2^3)$ and $V=v_1+v_2=(1-\varepsilon_1)g_1(4+8h_1^3)$. Hence $U-y_{2,u_2}=g_2(1-\varepsilon_2)(5-h_2^3)$ and $V-y_{2,v_4}=4g_1(1-\varepsilon_1)(5-4h_1^3)$.
\item The cross rows of $R$ determine $y_{2,p_{13}}=a(u_3+v_1)/2$, $y_{2,p_{14}}=b(y_{2,v_4}+u_4-v_1)/2$, $y_{2,p_{23}}=b(u_3-v_2-y_{2,u_2})/2$ and $y_{2,p_{24}}=-a(y_{2,u_2}+y_{2,v_4}-v_2-u_4)/2$, whose sum is
\[
S_2=\tfrac{a+b}2(U-y_{2,u_2})+\tfrac{a-b}2(V-y_{2,v_4})=\tfrac P2+2Q.
\]
\end{itemize}
By \eqref{eq:lam1}, $\lambda_1\cdot\beta_5=\nabla\Phi\cdot y_3+\nabla\Theta\cdot y_2+\Xi(y_0)=4P+12S_2-4(a+b)(U-y_{2,u_2})=12S_2$, and in the same way $\lambda_2\cdot\beta_5=3S_2$. Thus $\eta_{R,5}=3S_2\,(4,1)$. If $\varepsilon_1=1\ne\varepsilon_2$, then $Q=0$ and $\eta_{R,5}=\frac32P\,(4,1)$. If $\varepsilon_2=1\ne\varepsilon_1$, it is $6Q\,(4,1)$. Both are nonzero, since $a\pm b\ne0$, $|h_2^3|<5$ and $|4h_1^3|<5$.

\emph{Order $6$} ($\Sigma=0$, $\varepsilon_1=\varepsilon_2=1$). Now $\beta_2$ vanishes on all wing rows, so the wing part of $y_2$ is $0$, and $U=V=S_2=0$. By (I3), $\beta_4$ also vanishes on the wing rows, so $\nabla\Phi\cdot y_4=\nabla\Psi\cdot y_4=0$, and the quadratic terms of $\Phi$ and $\Psi$ in $y_2$ vanish. The cross rows determine $y_{3,p_{13}}=0$, $y_{3,p_{14}}=by_{3,v_4}/2=-7ab-7$, $y_{3,p_{23}}=-by_{3,u_2}/2=7ab-7$ and $y_{3,p_{24}}=-a(y_{3,u_2}+y_{3,v_4})/2=-14$, with the sum $S_3=-28$. So
\[
\lambda_1\cdot\beta_6=\nabla\Theta\cdot y_3=12S_3+4(a+b)y_{3,u_2}=-224,\qquad\lambda_2\cdot\beta_6=3S_3+(a-b)y_{3,v_4}=-56,
\]
and $\eta_{R,6}=-56\,(4,1)$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:d6B}}]
Every leading solution has $\eta_{R,n}\ne0$ for some $n\le6$: for $n=3$ at the $3888$ leading solutions with $\Sigma\ne0$, for $n=4$ at the $576$ with $\Sigma=0$ and $\varepsilon_1,\varepsilon_2\ne1$, for $n=5$ at the $576$ with $\Sigma=0$ and exactly one $\varepsilon_j=1$, and for $n=6$ at the remaining $144$. By Lemma~\ref{lem:lift} no branch has such a leading solution, and by Lemma~\ref{lem:branch} a place of the stated kind would yield one.
\end{proof}

\section{Two lemmas on triangles}\label{sec:tri}

\begin{lemma}\label{lem:tshape}
Let $P$ be a singular place of diagram $5$ of an irreducible curve $C\subseteq Y_m$, with $zw$-triangle $T$. Let $z^\circ_t$, $w^\circ_t$ be the coefficients of the positions of the bodies $t\in T$ at the exponent $1$, defined up to a common translation. Then $w^\circ_{tt'}=b\,z^\circ_{tt'}$ for some $b\ne0$, the leading coefficients of the $p_{tt'}$ are $p^\circ_{tt'}=s_{tt'}b^{-1/2}/z^\circ_{tt'}$ with signs $s_{tt'}=-s_{t't}$, and for every $t\in T$
\[
(C_t)\qquad\sum_{t'\in T\setminus t}\frac{m_{t'}s_{tt'}}{(z^\circ_{tt'})^2}=0 .
\]
If the masses of $T$ are $(1,4,4)$, the light body is the midpoint of the other two, in $z^\circ$ and in $w^\circ$. If the masses of $T=\{M,h,L\}$ are $(9,36,4)$, then $z^\circ_L-z^\circ_M=\frac13(z^\circ_h-z^\circ_M)$, and likewise in $w^\circ$.
\end{lemma}

\begin{proof}
The first assertion is proved as in \cite[\S5.3]{AK12}. The pairs of $T$ are $zw$-edges, with $\zeta=\omega=1$, so $e(z_{tt'})=e(w_{tt'})=1$ and $e(Z_{tt'})=e(W_{tt'})=-2$. No body is circled, and the only strokes are those of $T$. In the equation $z_t=\sum_{l\ne t}m_lZ_{tl}$ of a body $t\in T$, the left side and the terms with $l\notin T$ have exponents larger than $-2$. Comparing the coefficients of the exponent $-2$, we obtain $(\Psi z^\circ)_t=0$, where $(\Psi\xi)_t=\sum_{t'\in T}m_{t'}(p^\circ_{tt'})^3(\xi_t-\xi_{t'})$. In the same way $\Psi w^\circ=0$, and $\Psi\one=0$. The matrix $\Psi$ is not zero, so $\one$, $z^\circ$, $w^\circ$ are linearly dependent in $\C^3$. Since $w^\circ_{tt'}\ne0$, it follows that $w^\circ_{tt'}=b\,z^\circ_{tt'}$ with $b\ne0$. The rows $D_{tt'}$ become $(p^\circ_{tt'})^2b\,(z^\circ_{tt'})^2=1$, which proves the formula for $p^\circ_{tt'}$, with antisymmetric signs since $p_{tt'}$ is symmetric and $z^\circ_{tt'}$ is antisymmetric. Substituting it into $\Psi z^\circ=0$, we obtain $(C_t)$.

For the masses $(1,4,4)$ let $l$ be the light body and $h$, $h'$ the others, and normalize $z^\circ_{lh}=1$, $z^\circ_{lh'}=\rho$. Then $(C_l)$ reads $\rho^2=\pm1$, and $(C_h)$ reads $(\rho-1)^2=\pm4$. Among $\rho\in\{\pm1,\pm i\}$ only $\rho=-1$ satisfies the second condition, since $(\pm i-1)^2=\mp2i$ and $\rho=1$ would give $z^\circ_{hh'}=0$. So $z^\circ_{lh}=-z^\circ_{lh'}$. For the masses $(9,36,4)$ normalize $z^\circ_M=0$, $z^\circ_h=1$, $z^\circ_L=\rho$. Then $(C_M)$ reads $\rho^2=\pm\frac19$, and $(C_h)$ reads $(1-\rho)^2=\pm\frac49$. Among $\rho\in\{\pm\frac13,\pm\frac i3\}$ only $\rho=\frac13$ satisfies the second condition. In both cases the statement for $w^\circ$ follows from $w^\circ_{tt'}=b\,z^\circ_{tt'}$.
\end{proof}

\begin{lemma}\label{lem:wing}
No singular place of an irreducible curve $C\subseteq Y_m$ has diagram $7$ with a $z$-triangle or a $w$-triangle of three equal masses.
\end{lemma}

\begin{proof}
By the colour exchange $\sigma_c$ we may assume that the triangle of equal masses is the $z$-triangle $125$. By Lemma~\ref{lem:allcurves}(b) the type is $\pc v_7(a,b)$ with $0<a,b<1$: $x=a$ on $125$, $x=b$ on $345$ and $x=\frac32(a+b)-2$ on the cross pairs, where $(\zeta,\omega)=(3a-2,3b-2)$ \cite[Appendix~A]{Tom26}. By (O3), $(\zeta,\omega)=(3a-2,2-a)$ on the pairs of $125$, so there $e(Z)=-2$ and $e(W)=-\frac12(3\zeta+\omega)=2-4a$. On the cross pairs $e(Z)=4-\frac32a-\frac92b$ and $e(W)=4-\frac92a-\frac32b$, and
\begin{equation}\label{eq:H}
4-\tfrac32a-\tfrac92b>-2,\qquad 4-\tfrac92a-\tfrac32b>2-4a,
\end{equation}
because $a+3b<4$. There are no circles. By \eqref{eq:H}, the coefficients of the exponent $-2$ in the equations of bodies $1$ and $2$ therefore yield $Z^\circ_{12}:Z^\circ_{25}:Z^\circ_{51}=m_5:m_1:m_2$. We write the leading coefficients of $w_{12}$, $w_{25}$, $w_{51}$ as $\kappa\alpha/m_5$, $\kappa\beta/m_1$, $\kappa\gamma/m_2$. From $p_{kl}^2z_{kl}w_{kl}=1$ we have $z_{kl}=1/(w_{kl}^3Z_{kl}^2)$ and $W_{kl}=1/(z_{kl}^2w_{kl}^2Z_{kl})$. We obtain three relations.
\begin{itemize}
\item[(L)] $w_{12}+w_{25}+w_{51}=0$ gives $\alpha/m_5+\beta/m_1+\gamma/m_2=0$.
\item[(C)] $z_{12}+z_{25}+z_{51}=0$ becomes $m_5/\alpha^3+m_1/\beta^3+m_2/\gamma^3=0$.
\item[(Q)] In $w_{12}=(m_1+m_2)W_{12}+m_5(W_{15}-W_{25})+(\text{cross terms})$, the left side has the exponent $2-a>2-4a$, and the cross terms have larger exponents than $2-4a$ by \eqref{eq:H}. Hence $(m_1+m_2)\alpha^4/m_5=m_5(\beta^4/m_1+\gamma^4/m_2)$.
\end{itemize}
Let the three masses be equal, and let $e_1$, $e_2$, $e_3$ be the elementary symmetric functions of $\alpha$, $\beta$, $\gamma$. Then (L) gives $e_1=0$. Multiplied by $(\alpha\beta\gamma)^3$, (C) reads $(\alpha\beta)^3+(\beta\gamma)^3+(\gamma\alpha)^3=e_2^3-3e_1e_2e_3+3e_3^2=e_2^3+3e_3^2=0$. By Newton's identities with $e_1=0$, $\alpha^4+\beta^4+\gamma^4=2e_2^2$, so (Q) reads $3\alpha^4=2e_2^2$. If $e_2=0$, then $e_3=0$ and $\alpha=\beta=\gamma=0$, which is impossible. Otherwise, since the relations are homogeneous, we may take $e_2=-3$. Then $e_3^2=9$ and $\alpha^4=6$. From $\alpha^3=3\alpha+e_3$ we get $3\alpha^2+e_3\alpha=6$, and multiplying by $\alpha$ and using the cubic again, $e_3\alpha^2+3\alpha+3e_3=0$. Eliminating $\alpha^2$, we obtain $(9-e_3^2)\alpha+15e_3=0$, so $e_3=0$, which contradicts $e_3^2=9$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:A} and~\ref{thm:B}}\label{sec:AB}

In this section $A=(1,4,4,4,4)$ and $B=(1,1,4,4,4)$, up to positive scaling and permutation of the bodies (\S\ref{ss:slice}). At $A$ we write $L$ for the body of mass $1$ and $h$, $h'$ for heavy bodies. At $B$ we write $l$, $l'$ for the bodies of mass $1$ and $h$, $h'$, $h''$ for the heavy ones. We use the numbering of the bodies of \cite[Fig.~11]{AK12} for each diagram, so that a \emph{labelling} assigns the masses to the bodies $1,\dots,5$ of the figure.

\subsection{The mass conditions}\label{ss:ABconditions}
The conditions of \cite[\S8]{AK12} that we use are (23) for diagrams $1$, $4$ and $5$ on the triangle $T=\{3,4,5\}$, (29) for diagram $3$, (32) for diagram $6$, (36) for diagram $10$ and (40) for diagrams $8$, $12$ and $13$ \cite[\S2.6 and proof of Theorem~3.12]{Tom26} and Lemma~\ref{lem:allcurves}(c). For diagram $11$, \cite[\S\S8.10--8.13]{AK12} derive both (36) and (40), but we use only that one of them holds. They are evaluated directly from $1^{-1/2}=1$ and $4^{-1/2}=\frac12$.

\begin{lemma}\label{lem:ABconditions}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Condition \textup{(23)}, one of $m_3^{-1/2},m_4^{-1/2},m_5^{-1/2}$ being the sum of the other two, holds if and only if the masses of $T$ are $1,4,4$: at $A$ if and only if $L\in T$, and at $B$ if and only if $T=\{l,h,h'\}$. Condition \textup{(36)} is the same condition on $\{1,2,5\}$.
\item Condition \textup{(29)}, $m_1m_3=m_2m_4$ for diagram $3$ with centre $5$ and diagonals $13$, $24$, holds at $A$ if and only if the centre is $L$, and at $B$ if and only if the centre is heavy and the diagonals are $\{l,h\}$ and $\{l',h'\}$.
\item Condition \textup{(32)}, $m_1=m_2$ and $m_3=m_4$ for diagram $6$ with centre $5$ and wings $\{1,2,5\}$, $\{3,4,5\}$, holds at $A$ if and only if the centre is $L$, and at $B$ if and only if the centre is heavy and the two light bodies lie in one wing.
\item Condition \textup{(40)}, $m_5^2(m_1+m_2)^4=m_1^3m_2^3$, holds if and only if body $5$ is light and bodies $1$ and $2$ are heavy.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\frac12=\frac12+\frac12$ fails, $1=\frac12+\frac12$ holds, and $1=1+\frac12$ fails. (b) and (c) follow by comparing the masses of the two diagonals or of the two wings. (d) The condition holds for $(m_5;m_1,m_2)=(1;4,4)$, since $8^4=4^6$, and fails for $(4;4,4)$, $(1;1,4)$, $(4;1,4)$ and $(4;1,1)$: $16\cdot8^4\ne4^6$, $5^4\ne4^3$, $16\cdot5^4\ne4^3$ and $16\cdot2^4\ne1$.
\end{proof}

\subsection{Two functionals}\label{ss:functionals}
The proofs of Theorems~\ref{thm:A} and~\ref{thm:B} apply Lemma~\ref{lem:lex} to the following functionals. At $A$ let $s_1(x)$ be the sum of the coordinates $x_{kl}$ over the four pairs that contain $L$ and $s_2(x)$ the sum over the six heavy pairs, and put
\[
f=3s_1-2s_2 .
\]
At $B$ let $c(x)$ be the sum over the six pairs of a light and a heavy body, $w(x)$ the sum over the three heavy pairs, and put
\[
\varphi=c-w-2x_{ll'} .
\]
With these coefficients, $f$ is negative on the types of diagram $3$ with centre $L$, zero on the type of diagram $16$ and positive on every other type that is not excluded, and $\varphi$ is positive on every type that is not excluded. The next proposition lists their values on the types of singular places. It uses Lemma~\ref{lem:allcurves}(b) for the types and \cite[Lemma~3.6]{Tom26} for diagrams $1$ and $4$. In the table, $a$, $b$, $c$ and $t$ are the parameters of the types in Lemma~\ref{lem:allcurves}(b), with $0<a,b<1$, $0<c<1$ for diagram $10$, $0\le c<1$ for diagram $14$, and $0<t<1$. For diagram $14$, $j$ is the isolated body, and the three values are those of $\pc u_c(j)$, of $\sigma_k(j)(t)$ with $k=L$, resp.\ $k$ light, and of $\sigma_k(j)(t)$ with $k$ heavy.

\begin{proposition}\label{prop:values}
Let $C$ be an irreducible curve in $Y_A$, resp.\ $Y_B$, and $P$ a singular place of $C$ with a diagram other than $5$. Then the diagram and the labelling of $P$ are among those of Table~\ref{tab:values}, and $f(x(P))$, resp.\ $\varphi(x(P))$, is as listed. Diagrams $2$, $9$ and $15$ do not occur.
\end{proposition}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{6.3cm}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
diagram and labelling & value & excluded by\\
\midrule
\multicolumn{3}{@{}l}{\emph{at $A$, the value of $f$}}\\
$1$; $4$: $L\in T$ & $a+4$; $5$ & \\
$3$: centre $L$ & $-16$ & Corollary~\ref{cor:d3}, unless $C\subseteq\cC_A$\\
$6$: centre $L$ & $16$ & \\
$7$: centre $L$ & $16-8(a+b)$ & \\
$7$: heavy centre & & Lemma~\ref{lem:wing}\\
$8$: centre $L$ & $16-8a$ & \\
$10$: $L\in\{1,2\}$; centre $L$ & $3-3c$; $8-8c$ & \\
$11$--$13$: $L\in\{1,2\}$ (diagram $11$); centre $L$ & $3$; $8$ & \\
$14$: $j$ heavy & $3-3c$; $3+3t$; $3+\frac t2$ & \\
$14$: $j=L$ & & Lemma~\ref{lem:allcurves}(c), \cite[Lemma~9.5]{Tom26}, $\nu=1$\\
$16$ & $0$, and $\sum_{k<l}x_{kl}=10$ & \\
\midrule
\multicolumn{3}{@{}l}{\emph{at $B$, the value of $\varphi$}}\\
$1$; $4$: $T=\{l,h,h'\}$ & $2-\frac a2$; $\frac32$ & \\
$3$: heavy centre, diagonals $\{l,h\}$, $\{l',h'\}$ & & Lemma~\ref{lem:allcurves}(c), \cite[Theorem~3.9]{Tom26}\\
$6$: heavy centre, both light bodies in one wing & & Theorem~\ref{thm:d6B}\\
$7$: heavy centre, a wing of three heavy bodies & & Lemma~\ref{lem:wing}\\
$7$: heavy centre, wings $\{h,l,h'\}$, $\{h,l',h''\}$ & $2-\frac{a+b}2$ & \\
$7$: light centre & $a$ or $b$ & \\
$8$: light centre & $a$ & \\
$10$: heavy centre, $\{1,2\}=\{l,h'\}$; light centre & $\frac32-\frac c2$; $1$ & \\
$11$--$13$: heavy centre, $\{1,2\}=\{l,h'\}$ (diagram $11$); light centre & $\frac32$; $1$ & \\
$14$: $j$ heavy & $1$; $1+\frac t2$; $1-\frac t2$ & \\
$14$: $j$ light & & Lemma~\ref{lem:allcurves}(c), \cite[Lemma~9.5]{Tom26}, $\nu=\frac14$\\
$16$ & $1$ & \\
\bottomrule
\end{tabular}
\caption{The values of $f$ at $A$ and of $\varphi$ at $B$ on the types of singular places, by diagram and labelling. The last column names the result that excludes the place.}\label{tab:values}
\end{table}

\begin{proof}
By Lemma~\ref{lem:allcurves}(c), Proposition~7.1, Theorem~5.37 and Corollary~5.19 of \cite{Tom26} exclude diagrams $2$, $9$ and $15$. By Lemma~\ref{lem:ABconditions} the labellings are those of the table, except for diagram $7$, for which we use no condition. At $A$ the wing of a diagram $7$ with a heavy centre that does not contain $L$ consists of three heavy bodies, and at $B$ the wings of a diagram $7$ with a heavy centre either are $\{h,l,h'\}$ and $\{h,l',h''\}$ or include a wing of three heavy bodies. We obtain the values by evaluating $f$ and $\varphi$ on the types. For example, diagram $1$ at $A$ has the type $x=a$ on $T=\{L,h,h'\}$, $x=0$ on the other pair and $x=\frac32a-2$ on the six pairs between them, by \cite[Lemma~3.6]{Tom26}. So $s_1=5a-4$, $s_2=7a-8$ and $f=a+4$. At a place of diagram $14$ with $j=L$ at $A$, or with $j$ light at $B$, the cluster has the masses $(4,4,4,4)$, resp.\ $(1,4,4,4)$, so its leading coefficients would solve $\mathrm{K14}(1,1,1,\nu)$ with $\nu=1$, resp.\ $\nu=\frac14$, up to scaling and relabelling (\S\ref{ss:places}). For diagram $3$ at $B$, \cite[Theorem~3.9]{Tom26} and Lemma~\ref{lem:allcurves}(c) require that one of $m_l^{-3/2}=1$, $m_{h}^{-3/2}=\frac18$ and $m_s^{-1}M_{Q_s}^{-1/2}=\frac1{4\sqrt{10}}$ be the sum of the other two, where $s$ is the centre. None of them is.
\end{proof}

\subsection{Diagram 5}\label{ss:d5}
At a place of diagram $5$ the bodies $A$, $B$ outside the $zw$-triangle $T$ have no strokes. So each of them is in one of the modes of Lemma~\ref{lem:allcurves}(b) relative to $T$: F with parameter $c$, Z1 with parameter $\bar\omega$, Zs$_{t_0}$ with parameters $s$ and $\bar\omega$, and their mirrors W1 and Ws$_{t_0}$, where $c<1$, $\bar\omega<1$, $1<s<2$, $s+\bar\omega<2$, $2s+\bar\omega<3$ and $2s+3\bar\omega<5$.

\begin{lemma}\label{lem:d5A}
At a place of diagram $5$ at $A$, $f(x(P))>0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ABconditions}(a), $T=\{L,h,h'\}$, and the other two bodies $a$, $b$ are heavy. Then
\[
f=4+g_a+g_b-2x_{ab},\qquad g_X=3x_{XL}-2x_{Xh}-2x_{Xh'} .
\]
In the modes F, Z1, Zs$_L$ and Zs$_h$, $g_X$ equals $-c$, $-\frac{1+\bar\omega}2$, $\frac{3s-4-\bar\omega}2$ and $\frac{1-2s-\bar\omega}2$, and the mirror modes give the same values. Each of these is larger than $-1$, by $c<1$, $\bar\omega<1$, $s>1$ and $2s+\bar\omega<3$. Since $x_{ab}\le1$ by (O1), $f>0$.
\end{proof}

\begin{lemma}\label{lem:d5B}
At a place of diagram $5$ at $B$, $\varphi(x(P))>0$.
\end{lemma}

The proof, a case analysis over the modes of the two outer bodies, is given in Appendix~\ref{app:d5B}.

\subsection{The proofs}\label{ss:ABproofs}
\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
Let $C\subseteq Y_A$ be an irreducible curve that is not one of the $36$ curves of $\cC_A$. By Corollary~\ref{cor:d3}, no singular place of $C$ has diagram $3$. By Proposition~\ref{prop:values} and Lemma~\ref{lem:d5A}, $f(x(P))\ge0$ at every singular place $P$, with equality only for diagram $16$, where $\sum_{k<l}x_{kl}=10$. This contradicts Lemma~\ref{lem:lex}, applied to $(f,\sum_{k<l}x_{kl})$. Hence every irreducible curve in $Y_A$ is one of the $36$ curves.

Let $Z$ be an irreducible component of $Y_A$ of dimension at least $2$. The $36$ curves meet $Z$ in a proper closed subset. Through a point of $Z$ outside them there is an irreducible curve in $Z$, which is not one of the $36$, a contradiction. Therefore every irreducible component of $Y_A$ is one of the $36$ curves or a point, and $Y_A=\cC_A\cup F$ with $F$ finite. By Theorem~\ref{thm:36} the curves are pairwise disjoint, $18$ of genus $3$ and $18$ rational. By \S\ref{ss:real} they contain the modified Roberts continuum, and by Proposition~\ref{prop:real} no point of them corresponds to a positive normalized central configuration.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}}]
Let $C\subseteq Y_B$ be an irreducible curve. By Proposition~\ref{prop:values} and Lemma~\ref{lem:d5B}, $\varphi(x(P))>0$ at every singular place $P$ of $C$. This contradicts Lemma~\ref{lem:lex}. Hence $Y_B$ contains no irreducible curve, and it is finite.
\end{proof}

\section{The mass point \texorpdfstring{$P_1$}{P1}}\label{sec:P1}

In this section $m=P_1=(9,36,36,36,4)$, which is enough by scaling and relabelling (\S\ref{ss:slice}). We write $M$ for the body of mass $9$, $h$, $h'$, $h''$ for the bodies of mass $36$, and $L$ for the body of mass $4$. Let $C\subseteq Y_m$ be an irreducible curve on which $U\not\equiv0$. Then all results of \cite{Tom26} apply to $C$, in particular \cite[Lemma~3.3]{Tom26}, the types of \cite[Table~1]{Tom26} with the ranges given there, and \cite[Theorem~3.12]{Tom26} with \cite[Table~2]{Tom26} for diagram $7$. We show that no such curve exists. We use the labels of \cite[\S3.4]{Tom26} for the conditions of \cite[\S8]{AK12}: $\lab{E}(T)$ is condition (23) on a triangle $T$, $\lab{H}(D_1|D_2)$ is the product condition (29) for the diagonals $D_1$, $D_2$, $\lab{D6}(ab|cd)$ is condition (32), $m_a=m_b$ and $m_c=m_d$, and $\lab{R}(ab;s)$ is the condition $m_s^2(m_a+m_b)^4=m_a^3m_b^3$ of (40).

\begin{lemma}\label{lem:P1labels}
With $x_i=m_i^{-1/2}$, that is $x_M=\frac13$, $x_h=\frac16$, $x_L=\frac12$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lab{E}(T)$ holds if and only if $M\in T$;
\item $\lab{H}(D_1|D_2)$ holds for no centre and no diagonals, and $\lab{D6}(ab|cd)$ for no disjoint pairs;
\item $\lab{R}(ab;s)$ holds if and only if $s=M$ and $a$, $b$ are heavy.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\frac13=\frac16+\frac16$ on $\{M,h,h'\}$ and $\frac12=\frac13+\frac16$ on $\{M,h,L\}$. On $\{h,h',h''\}$, $\frac16\ne\frac13$, and on $\{h,h',L\}$, $\frac12\ne\frac13$ and $\frac16\ne\frac23$.
(b) For the centre $L$ the products of the pairs are $9\cdot36$ and $36^2$, for the centre $M$ they are $36\cdot4$ and $36^2$, and for a heavy centre $9\cdot36$ and $36\cdot4$, or $9\cdot4$ and $36^2$. Only the heavy bodies have equal masses, and they do not form two disjoint pairs.
(c) $\lab{R}(hh';M)$ holds, since $81\cdot72^4=36^6$. Up to permutations of the heavy bodies the other labels are $\lab{R}(hh';L)$, $\lab{R}(Mh;L)$, $\lab{R}(Mh';h)$, $\lab{R}(h'h'';h)$, $\lab{R}(h'L;h)$, $\lab{R}(ML;h)$ and $\lab{R}(hL;M)$, and they fail: $16\cdot72^4\ne36^6$, $16\cdot45^4\ne9^3\cdot36^3$, $36^2\cdot45^4\ne9^3\cdot36^3$, $36^2\cdot72^4\ne36^6$, $36^2\cdot40^4\ne36^3\cdot4^3$, $36^2\cdot13^4\ne9^3\cdot4^3$ and $81\cdot40^4\ne36^3\cdot4^3$.
\end{proof}

As in \S\ref{sec:AB}, we apply Lemma~\ref{lem:lex}, now to the functionals
\[
f_1=s_{MH}-s_{HH},\qquad g=\tfrac32x_{ML}-s_{HH},
\]
where $s_{MH}$ is the sum of the coordinates $x_{kl}$ over the three pairs $Mh$ and $s_{HH}$ the sum over the three pairs of heavy bodies.

\begin{proposition}\label{prop:P1values}
Let $P$ be a singular place of $C$ with a diagram other than $5$. Then $f_1(x(P))\ge0$, with equality only at places of diagram $10$ or $11$ whose $zw$-triangle is $\{h,M,L\}$, with centre $h$. At these places $g(x(P))=\frac32-3c\ge\frac12$ for diagram $10$ and $g(x(P))=\frac32$ for diagram $11$.
\end{proposition}

\begin{proof}
Diagrams $2$, $9$ and $15$ do not occur by \cite[Proposition~7.1, Theorem~5.37 and Corollary~5.19]{Tom26}, and diagram $16$ does not occur by \cite[Lemma~3.3]{Tom26}. By Lemma~\ref{lem:P1labels}(b) and \cite[\S8]{AK12}, diagrams $3$ and $6$ do not occur. A place of diagram $14$ with isolated body $M$, resp.\ $L$, would give a solution of $\mathrm{K14}$ at the cluster masses $(36,36,36,4)$, resp.\ $(9,36,36,36)$, that is, of $\mathrm{K14}(1,1,1,\nu)$ with $\nu=\frac19$, resp.\ $\nu=\frac14$, up to scaling and relabelling \cite[Theorem~3.13]{Tom26}. By \cite[Lemma~9.5]{Tom26} neither exists. For diagram $7$ with centre $h$ and wings $\{h,M,L\}$, $\{h,h',h''\}$, Lemma~\ref{lem:wing} applies. On the remaining types, $f_1$ takes the following values, by Lemma~\ref{lem:P1labels}, \cite[Table~1, Lemma~3.6 and Table~2]{Tom26} and the conditions of \S\ref{ss:ABconditions}. We write $a'$, $b'$ for the parameters of diagram~$7$, $\mathrm{LA}$ for the line $4a'+3b'=4$ and $\mathrm{LB}$ for $3a'+4b'=4$.
\begin{itemize}
\item Diagram $1$: $f_1=\frac{4-a}2$ for $T=\{M,h,h'\}$ and $f_1=a$ for $T=\{M,h,L\}$, with $0<a<1$. Diagram $4$: $f_1=\frac32$, resp.\ $1$.
\item Diagram $7$ with centre $M$ and wings $\{M,h,h'\}$, $\{M,h'',L\}$, where we write $A$ for the $z$-wing and $B$ for the $w$-wing: the labels $\lab{E}(A)$, $\lab{E}(B)$ hold, and $\lab{R}$ holds on the wing of three bodies $M,h,h'$ only. By \cite[Table~2]{Tom26} the type lies on or above $\mathrm{LA}$, resp.\ $\mathrm{LB}$, if that wing is the $z$-wing, resp.\ the $w$-wing, and $f_1=4-2(a'+b')\ge\frac43$, as $a'+b'\le\frac43$.
\item Diagram $7$ with centre $L$ and wings $\{L,M,h\}$, $\{L,h',h''\}$, or with centre $h$ and wings $\{h,M,h'\}$, $\{h,h'',L\}$: only the label $\lab{E}$ of the wing that contains $M$ holds. If it is the $z$-wing, the type lies on $\mathrm{LB}$ strictly above $\mathrm{LA}$, so $a'>\frac47$ and $f_1=a'-b'=\frac74a'-1>0$. If it is the $w$-wing, the mirror statement shows that $f_1=b'-a'>0$.
\item Diagram $8$: by (40) the centre is $M$ and bodies $1$ and $2$ are heavy, and $f_1=4-2a>0$.
\item Diagrams $10$ and $11$: by (36), resp.\ (36) or (40), the $zw$-triangle $\{1,2,5\}$ contains $M$. With $0\le c\le\frac13$, and $c=0$ for diagram $11$, $f_1$ is $0$ if the $zw$-triangle is $\{h,M,L\}$ with centre $h$, $1-c$ if the centre is $L$ or the $zw$-triangle is $\{M,h,h'\}$ with a heavy centre, and $2-2c$ if the centre is $M$. In the first case $x_{ML}=1$ and $s_{HH}=3c$, so $g=\frac32-3c$.
\item Diagrams $12$ and $13$: by (40) the centre is $M$ and bodies $1$ and $2$ are heavy, and $f_1=2$.
\item Diagram $14$ with a heavy isolated body: $f_1\ge1$ on $\pc u_0(h)$ and on every $\sigma_k(h)(t)$.
\end{itemize}
These values are nonnegative, and zero only in the stated case.
\end{proof}

\begin{lemma}\label{lem:P1d5}
At a place of diagram $5$ of $C$, $f_1(x(P))>0$.
\end{lemma}

The proof is a case analysis over the modes of the two outer bodies, like that of Lemma~\ref{lem:d5B}, and we give it in Appendix~\ref{app:d5P1}.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:P1}}]
By scaling and relabelling we may take $m=P_1$. Suppose that $C\subseteq Y_m$ is an irreducible curve with $U\not\equiv0$. By Proposition~\ref{prop:P1values} and Lemma~\ref{lem:P1d5}, $f_1(x(P))\ge0$ at every singular place $P$ of $C$, and $g(x(P))>0$ where $f_1(x(P))=0$. This contradicts Lemma~\ref{lem:lex}. Hence $U\equiv0$ on every irreducible curve in $Y_m$.
\end{proof}

Theorem~\ref{thm:P1} says that $P_1$ is settled. The points of $Y_m$ with $U\ne0$ form a finite set: every irreducible component of $Y_m$ of positive dimension is a union of irreducible curves, on each of which $U\equiv0$. The positive normalized central configurations lie in this finite set, since $U>0$ there.

\section{Places of diagrams 1 and 4}\label{sec:torque}

In this section $m\in(\R_{>0})^5$ is arbitrary and $C\subseteq Y_m$ is an irreducible curve. At a place of diagram $1$ or $4$ with triangle $T$, condition (23) of \cite{AK12} is $\lab{E}(T)$, a hypersurface in the masses. The torque identity of \cite[\S5.0]{AK12} yields a second relation, which also involves the masses of the other two bodies.

We use the polynomials
\[
A_a=s^6(s+2)(1-s)(1+s)^6,\qquad A_b=(2s+1)(1-s)(1+s)^6,\qquad A_c=s^6(s+2)(2s+1),
\]
and $P_{14}=A_c-A_a-A_b$ and $P_{28}=(A_b-A_a-A_c)^2-4A_aA_c$, which lie in $\Z[s]$ and have degrees $14$ and $28$. Let
\[
\Xi(X)=\sum_{k=0}^{28}c_{2k}X^{2k},\qquad c_{56-2k}=c_{2k},
\]
with
\begin{align*}
(c_0,c_2,\dots,c_{8})&=(1,\,40,\,-926,\,-23224,\,512795),\\
(c_{10},c_{12},\dots,c_{18})&=(-2049680,\,-31884,\,8113392,\,-28533847,\,-13730312),\\
(c_{20},c_{22},\dots,c_{28})&=(36197566,\,13354904,\,15851835,\,-139882848,\,-47991080).
\end{align*}

\begin{lemma}\cert\label{lem:torquepoly}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In $(0,1)$ the polynomial $P_{14}$ has exactly one root $s_1$, $P_{28}$ has exactly two roots $s_2<s_3$, and $A_a-A_b-A_c$ has none. The roots lie in the intervals
\begin{align*}
s_1&\in[0.976893651953910,\,0.976893651953911],\\
s_2&\in[0.837339342761276,\,0.837339342761277],\\
s_3&\in[0.988353917708555,\,0.988353917708556].
\end{align*}
\item $\Res_s\big(P_{14},\,A_b(X^2-1)^2-4X^2A_a\big)=-81\,\Xi$, and $\Xi$ is irreducible over $\Q$.
\item Let $y_1=A_a(s_1)/A_b(s_1)=s_1^6(s_1+2)/(2s_1+1)$ and $\xi_1=\sqrt{y_1}+\sqrt{1+y_1}$. Then $\xi_1$ is the only root of $\Xi$ in $(1,\infty)$, and $\xi_1\in[2.3055544026389899254,\,2.3055544026389899255]$. In particular, $\xi_1$ is algebraic of degree $56$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) Since $1/\xi_1=\sqrt{1+y_1}-\sqrt{y_1}$, we have $(\xi_1-1/\xi_1)^2=4y_1$, so $A_b(s_1)(X^2-1)^2-4X^2A_a(s_1)$ vanishes at $X=\xi_1$. As $P_{14}$ is monic, the resultant of (b) is the product of the polynomials $A_b(\sigma)(X^2-1)^2-4X^2A_a(\sigma)$ over the roots $\sigma$ of $P_{14}$. Hence $\Xi(\xi_1)=0$, and $\xi_1>1$. The other statements are exact computations over $\Q$: the resultant and the factorization of $\Xi$ over $\Q$; the numbers of roots of $P_{14}$, $P_{28}$ and $A_a-A_b-A_c$ in $(0,\frac9{10})$ and in $(\frac9{10},1)$, and of $\Xi$ in $(1,\infty)$, counted by Sturm sequences; and the signs at the ends of the stated intervals.
\end{proof}

\begin{theorem}\label{thm:torque}
Let $P$ be a singular place of $C$ of diagram~$1$ or~$4$, with triangle $T$, and let $\{d,e\}$ be the complement of $T$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The leading coefficients of the $p_{kt}$ satisfy $\sum_{k\in\{d,e\}}\sum_{t\in T}m_km_t\,\hat p_{kt}=0$.
\item $\lab{E}(T)$ holds. Write $T=\{a,b,c\}$ with $x_c=x_a+x_b$, where $x_t=m_t^{-1/2}$, and $m_a\le m_b$, and put $s=x_b/x_a$. Then $s<1$, and either $s=s_1$ and $m_e/m_d\in\{\xi_1^{2/3},\xi_1^{-2/3}\}$, or $s\in\{s_2,s_3\}$ and $m_d=m_e$.
\end{enumerate}
\end{theorem}

In terms of the masses, the conditions of (b) say that $(m_a,m_b,m_c,m_d,m_e)$ is a positive multiple of
\[
(\lambda,\ \lambda s^{-2},\ \lambda(1+s)^{-2},\ 1,\ \theta),\qquad\lambda>0,\quad(s,\theta)\in\big\{(s_1,\xi_1^{2/3}),\,(s_1,\xi_1^{-2/3}),\,(s_2,1),\,(s_3,1)\big\},
\]
where $\xi_1^{2/3}=1.745220274547\dots$. Thus at positive masses the places of diagrams~$1$ and~$4$ occur only for masses on finitely many curves in the projective space of masses, three up to relabelling of the bodies, while $\lab{E}(T)$ defines a hypersurface. In particular, no such place exists if two masses of $T$ are equal. This is the case at $(1,4,4,4,4)$ and $(1,1,4,4,4)$, where $\lab{E}(T)$ holds only for triangles with the masses $1$, $4$, $4$.

\begin{proof}
We write $a'$ for the parameter $a$ of the type of a place of diagram~$1$ \cite[Table~1]{Tom26}, to keep $a$ for a body, and put $a'=1$ for diagram~$4$. Let $\mu=3a'-2$, so that $\mu\le1$. After an exchange of the colours if necessary, $de$ is a $z$-edge with $z$-circles $d$ and $e$, and $T$ is a $w$-triangle (diagram~$1$) or a $zw$-triangle (diagram~$4$) without circles. By Lemma~\ref{lem:allcurves}(b), \cite[Lemma~3.6]{Tom26} and (O3), (O6), $(\zeta_{kl},\omega_{kl})$ is $(2-a',\mu)$ on the pairs of $T$, $(-2,\mu)$ on the six pairs $kt$ with $k\in\{d,e\}$ and $t\in T$, and $(-2,2)$ on $de$. Since $d$ and $e$ are $z$-circled and no body of $T$ is, $e(z_d)=e(z_e)=-2<e(z_t)$ for $t\in T$ \cite[Lemma~3.1]{Tom26}. As in the proof of \cite[Lemma~3.6]{Tom26}, Proposition~1 of \cite{AK12} with the colours exchanged shows that $e(w_d),e(w_e)\ge2$, since $\omega_{de}=2>\mu=\omega_{te}$ and $\zeta_{de}=\zeta_{te}=-2$. Hence $e(w_t)=\mu$ and $\hat w_t=-\hat w_{dt}\ne0$ for $t\in T$, the leading coefficients of $z_{kt}$ and $w_{kt}$ are $\hat z_k$ and $-\hat w_t$ for $k\in\{d,e\}$, and the rows $D_{kt}$ become
\begin{equation}\label{eq:torquelead}
\hat p_{kt}^2\,\hat z_k\,\hat w_t=-1\qquad(k\in\{d,e\},\ t\in T).
\end{equation}

(a) We multiply the equations $z_k=\sum_{l\ne k}m_lp_{kl}^3z_{kl}$ and $w_k=\sum_{l\ne k}m_lp_{kl}^3w_{kl}$ of \cite[(2.1)]{Tom26} by $m_kw_k$ and by $m_kz_k$, subtract, and sum over $k\in\{d,e\}$. The terms with $l\in\{d,e\}$ cancel in pairs, and we obtain the torque identity of \cite[\S5.0]{AK12},
\[
\textstyle\sum_{k\in\{d,e\}}\sum_{t\in T}m_km_tp_{kt}^3\,(z_kw_t-w_kz_t)=0 .
\]
The terms $p_{kt}^3z_kw_t$ have the exponent $\frac32(2-\mu)+\mu-2=1-\frac\mu2$ and, by \eqref{eq:torquelead}, the leading coefficients $-\hat p_{kt}$. The terms $p_{kt}^3w_kz_t$ have larger exponents, as $e(w_kz_t)>0>\mu-2=e(z_kw_t)$. Comparing the coefficients of the exponent $1-\frac\mu2$, we obtain (a).

(b) Let $t\in T$. In the equations $z_t=\sum_{l\ne t}m_lZ_{tl}$ and $w_t=\sum_{l\ne t}m_lW_{tl}$, where $Z_{tl}=p_{tl}^3z_{tl}$ and $W_{tl}=p_{tl}^3w_{tl}$, the terms with $l\in T$ have the exponents $2-4a'$ and $-2$, and those with $l\in\{d,e\}$ the larger exponents $4-\frac92a'$ and $4-\frac32a'$. Also $e(w_t)=\mu>-2$ and $e(z_t)>2-4a'$. For the latter, let $z_T$ be the centre of mass of $T$. Then $M_T(z_t-z_T)=\sum_{t'\in T}m_{t'}z_{tt'}$ has an exponent at least $2-a'$, and $M_Tz_T=\sum_{t'\in T}\sum_{k\in\{d,e\}}m_{t'}m_kZ_{t'k}$ has an exponent at least $4-\frac92a'$. Comparing the coefficients of the exponents $2-4a'$ and $-2$, we obtain
\[
\textstyle\sum_{t'\in T\setminus\{t\}}m_{t'}\hat Z_{tt'}=\sum_{t'\in T\setminus\{t\}}m_{t'}\hat W_{tt'}=0,
\]
which are the relations (21) and (22) of \cite{AK12}. We conclude as in \cite[\S5.3]{AK12}. Writing $T=\{a,b,c\}$, these relations say that $\hat Z_{ab}/m_c=\hat Z_{bc}/m_a=\hat Z_{ca}/m_b$, and the same for $\hat W$. As $\hat Z_{tt'}/\hat W_{tt'}=\hat z_{tt'}/\hat w_{tt'}$, there is $\rho\ne0$ with $\hat w_{tt'}=\rho\hat z_{tt'}$ on the three pairs. Then $\hat Z_{tt'}^2=\hat p_{tt'}^6\hat z_{tt'}^2=\rho^{-3}\hat z_{tt'}^{-4}$, so the numbers $m_{t''}\hat z_{tt'}^2$, with $t''$ the third body, agree up to sign. Hence $\hat z_{bc}=\lambda\epsilon_ax_a$, $\hat z_{ca}=\lambda\epsilon_bx_b$ and $\hat z_{ab}=\lambda\epsilon_cx_c$ with $\lambda\ne0$ and $\epsilon_t^4=1$, and $\epsilon_ax_a+\epsilon_bx_b+\epsilon_cx_c=0$. If $\epsilon_b/\epsilon_a=\pm i$, the imaginary part of this relation, divided by $\epsilon_a$, forces $\epsilon_c/\epsilon_a=\mp i$ and $x_b=x_c$, and its real part gives $x_a=0$. Hence $\epsilon_b/\epsilon_a$ and likewise $\epsilon_c/\epsilon_a$ are $\pm1$, and one of $x_a$, $x_b$, $x_c$ is the sum of the other two. This is $\lab{E}(T)$.

We now name the bodies of $T$ as in (b). Since $x_c=x_a+x_b$, the relation $\epsilon_ax_a+\epsilon_bx_b+\epsilon_cx_c=0$ forces $\epsilon_a=\epsilon_b=-\epsilon_c$. After replacing $\lambda$ by $\lambda\epsilon_a$, $\hat z_{tt'}=\lambda(z^0_t-z^0_{t'})$ with $z^0_a=-x_b$, $z^0_c=0$ and $z^0_b=x_a$. The centre of mass gives $\sum_{t\in T}m_t\hat w_t=0$, as $e(w_d),e(w_e)>\mu$. Hence $\hat w_t=\rho\lambda r_t$ with $r_t=z^0_t-\sum_{t'\in T}m_{t'}z^0_{t'}/M_T$, and $r_t\ne0$ as $\hat w_t\ne0$. The relations below are homogeneous in $(x_a,x_b)$, and we take $x_a=1$ and $x_b=s$, so that $m_a=1$, $m_b=s^{-2}$, $m_c=(1+s)^{-2}$ and
\[
r_a=-\frac{2s+1}{s^2+s+1},\qquad r_b=\frac{s^2(s+2)}{s^2+s+1},\qquad r_c=\frac{(s-1)(s+1)^2}{s^2+s+1}.
\]
So $s\ne1$, that is, $s<1$, and then $r_a,r_c<0<r_b$.

The centre of mass also gives $m_d\hat z_d+m_e\hat z_e=0$, as $e(z_t)>-2$, so $\hat z_d=m_e\hat c$ and $\hat z_e=-m_d\hat c$ with $\hat c\ne0$. For real $r\ne0$ we write $r^{-1/2}$ for $|r|^{-1/2}$ if $r>0$ and for $i|r|^{-1/2}$ if $r<0$. Let $K$ be a square root of $-1/(\hat c\rho\lambda)$. By \eqref{eq:torquelead}, $\hat p_{dt}=\epsilon_{dt}Km_e^{-1/2}r_t^{-1/2}$ and $\hat p_{et}=\epsilon_{et}Km_d^{-1/2}(-r_t)^{-1/2}$ with signs $\epsilon_{kt}=\pm1$, and (a), divided by $Km_dm_e^{-1/2}$, becomes
\[
\textstyle\sum_{t\in T}m_t\big(\epsilon_{dt}\,r_t^{-1/2}+\xi\,\epsilon_{et}(-r_t)^{-1/2}\big)=0,\qquad\xi=(m_e/m_d)^{3/2}.
\]
With $g_t=m_t|r_t|^{-1/2}$, its real and imaginary parts are
\[
\epsilon_{db}g_b+\xi(\epsilon_{ea}g_a+\epsilon_{ec}g_c)=0,\qquad\epsilon_{da}g_a+\epsilon_{dc}g_c+\xi\epsilon_{eb}g_b=0 .
\]
Their product gives $(\epsilon_{da}g_a+\epsilon_{dc}g_c)(\epsilon_{ea}g_a+\epsilon_{ec}g_c)=\sigma_bg_b^2$, where $\sigma_t=\epsilon_{dt}\epsilon_{et}$. If $\sigma_a=\sigma_c$, the left side is $\sigma_a(g_a\pm g_c)^2$, so $\sigma_b=\sigma_a$ and $g_b=|g_a\pm g_c|$, and the second equation implies $\xi=1$. If $\sigma_a=-\sigma_c$, the left side is $\sigma_a(g_a^2-g_c^2)$, so $g_a^2=g_b^2+g_c^2$ or $g_c^2=g_a^2+g_b^2$, and in the second case the second equation gives $\xi=(g_c\pm g_a)/g_b$.

Finally, the formulas for $m_t$ and $r_t$ yield $g_t^2=(s^2+s+1)A_t(s)/D(s)$ with $D=s^6(1-s)(1+s)^6(2s+1)(s+2)>0$. The three cases are therefore: $P_{28}(s)=0$ and $\xi=1$; $A_a(s)-A_b(s)-A_c(s)=0$; and $P_{14}(s)=0$ and $\xi^{\pm1}=(\sqrt{A_c}+\sqrt{A_a})/\sqrt{A_b}=\sqrt y+\sqrt{1+y}$ with $y=A_a(s)/A_b(s)$. By Lemma~\ref{lem:torquepoly}, the first case leads to $s\in\{s_2,s_3\}$ and $m_d=m_e$, the second does not occur, and the third leads to $s=s_1$ and $\xi^{\pm1}=\xi_1$.
\end{proof}

For diagram~$4$, part~(a) is the condition $f_1=f_2$ of \cite[Lemma~8.9(a)]{CT26}. In their notation the bodies $d$, $e$ are $1$, $2$, and the leading coefficient $\hat p_{ik}$ corresponds to $D_{ik}$. With $S_i=\sum_{k\in T}m_kD_{ik}$ and \cite[Lemma~8.7(a)]{CT26}, the condition $f_1=f_2$ reads $m_1S_1+m_2S_2=0$, which is~(a).

\section{Verification}\label{sec:verification}

Only the proof of the statement marked $\dagger$, Lemma~\ref{lem:torquepoly}, includes computations. The computations on which some of the cited results of \cite{Tom26} rest are described and checked in \cite[\S12]{Tom26}. Table~\ref{tab:verif} lists the computations of this paper, the software on which they depend, and the computer checks of the hand proofs. The software is SymPy, FLINT through python-flint and mpmath, in Python; the supplementary material gives the versions. NumPy and SciPy are used only in floating-point steps that propose certificates or approximate values, which are then checked in exact arithmetic. The programs, their outputs and the checksums of all files are in the supplementary material.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
statement & computation and trusted software & checks\\
\midrule
Lemma~\ref{lem:torquepoly}\cert & resultant (SymPy); factorization over $\Q$ (FLINT); root counts by Sturm sequences and signs at the ends of the intervals in exact rational arithmetic (SymPy) & the root counts again by Descartes' rule of signs with bisection, in a separate implementation; an enclosure of $\xi_1$ in ball arithmetic from the interval of $s_1$ meets the interval of the root of $\Xi$; the displayed coefficients of $\Xi$ are compared with the computed ones\\
Theorem~\ref{thm:36} & hand proof & the twenty equations of the system of \cite{AK12} vanish on the nine sets $\cC'(\zeta_1,\zeta_2)$ of \S\ref{sec:curves} and their images under $(23)$ and $(34)$, $27$ sets in all, carried to $(1,4,4,4,4)$ by the exchange of bodies $1$ and $5$ (SymPy)\\
Lemma~\ref{lem:d3a} & hand proof & the weighted rows recomputed from the equations; the identities of the proof checked in SymPy; all leading solutions lifted in exact arithmetic over $\Q(\zeta_{12})$ to order $7$, with a nonzero obstruction at order $3$, $4$ or $6$ at all but the $72$ balanced ones\\
\S\ref{ss:branches}, Lemma~\ref{lem:d3b} & hand proof & the $18$ weighted rows vanish identically on the $36$ branches; $\gamma\mapsto\tilde Y_\gamma(0)$ is the stated bijection (SymPy, exact in $\Q(\zeta_{12})$)\\
Theorem~\ref{thm:d6B} & hand proof & the weighted rows recomputed from the equations by two programs; the identities (I0)--(I3) and the rank in exact arithmetic (SymPy); the leading solutions and the obstructions of orders $3$ to $6$ at all $5184$ leading solutions, computed modulo a prime that splits completely in their field of definition, where a nonzero value proves that the obstruction does not vanish, and compared with the closed forms\\
Propositions~\ref{prop:values} and~\ref{prop:P1values} & hand proof & the values of $f$, $\varphi$ and $f_1$, $g$ on the types, for every labelling that satisfies the conditions used, in exact rational arithmetic, with the minima over the closures of the parameter ranges\\
Lemma~\ref{lem:P1d5} & hand proof & a branching over the alternatives of the relations of the place, in which every closed node carries a dual certificate verified in exact rational arithmetic\\
\bottomrule
\end{tabular}
\caption{The computation used in the proofs, and the checks of the hand proofs.}\label{tab:verif}
\end{table}

\appendix
\section{Diagram 5 at \texorpdfstring{$(1,1,4,4,4)$}{(1,1,4,4,4)}}\label{app:d5B}

We prove Lemma~\ref{lem:d5B}. By Lemma~\ref{lem:ABconditions}(a) the $zw$-triangle is $T=\{l,h,k\}$ with $h$, $k$ heavy, and the outer bodies are $A=l'$, of mass $1$, and $B=h''$, of mass $4$. Then
\[
\varphi=1+g_A+g'_B+x_{AB},\qquad g_A=x_{Ah}+x_{Ak}-2x_{Al},\qquad g'_B=x_{Bl}-x_{Bh}-x_{Bk}.
\]
The bodies $A$ and $B$ have no strokes. Each is in one of the modes of Lemma~\ref{lem:allcurves}(b) relative to $T$, and subscripts $A$, $B$ mark the parameters $c$ and $s$ of each body. In a mode in which a body is near $T$ in $z$, we write $\bar\alpha$, resp.\ $\bar\beta$, for its far $w$-exponent. The values of $g_A$ and $g'_B$ are as follows; the mode Zs$_k$ gives the values of Zs$_h$, and the modes W1, Ws$_t$ give those of Z1, Zs$_t$:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
mode & $g_A$ & $g'_B$\\
\midrule
F & $0$ & $-c_B$\\
Z1 & $0$ & $-\frac{1+\bar\beta}2$\\
Zs$_l$ & $1-s_A$ & $\frac{s_B-2-\bar\beta}2$\\
Zs$_h$ & $\frac{s_A-1}2$ & $-\frac{s_B+\bar\beta}2$\\
\bottomrule
\end{tabular}
\end{center}
The colour exchange $\sigma_c$ preserves $\varphi$ and exchanges the modes Z and W. It therefore suffices to treat the classes F/F, F/Z, Z/F, Z/Z and Z/W, where we write the mode of $A$ first and Z stands for Z1 or Zs.

\emph{Coordinates.} Let $z_c$ be the centre of mass of $T$, $a=z_A-z_c$ and $b=z_B-z_c$, with $\alpha=e(a)$ and $\beta=e(b)$, and let $\bar a$, $\bar b$, $\bar\alpha$, $\bar\beta$ be the analogues in $w$. In a mode near in $z$, $\bar\alpha$ is the far $w$-exponent, in agreement with the notation above. By Lemma~\ref{lem:tshape}, $l$ is the midpoint of $h$ and $k$ at the leading order, so $e(z_l-z_c)>1$, while $z_h-z_c$ and $z_k-z_c$ have the coefficients $h_1$ and $-h_1$ at the exponent $1$. Let $a_1$ be the coefficient of $a$ at the exponent $1$. In terms of $z$, the mode F means $\alpha<1$, Z1 means $a_1\notin\{0,\pm h_1\}$, Zs$_l$ means $a_1=0$, and Zs$_h$ means $a_1=h_1$.

\emph{Tools.} A function that vanishes identically on $C$ has the exponent $+\infty$; the relations below hold with this convention.
\begin{itemize}
\item[(R)] The equations of $A$ and $B$: $z_A=T_{zA}+4Z_{AB}$, $w_A=T_{wA}+4W_{AB}$, $z_B=T_{zB}-Z_{AB}$, $w_B=T_{wB}-W_{AB}$, where $T_{zA}=\sum_{t\in T}m_tZ_{At}$, and likewise for the others. In each equation the least exponent of the three terms is attained at least twice.
\item[(TS)] In the modes Zs one term dominates, so $e(T_{zA})=-\frac{s_A+3\bar\alpha}2$ and $e(T_{wA})=-\frac{3s_A+\bar\alpha}2$. In the mode F the three terms have the same leading coefficient up to sign and the factor $m_t$, and $\pm1\pm4\pm4\ne0$, so the exponents of $T_{zA}$, $T_{wA}$ are again those of their terms. In Z1 only the lower bounds $e(T_{zA})\ge-\frac{1+3\bar\alpha}2$ and $e(T_{wA})\ge-\frac{3+\bar\alpha}2$ hold. The same holds for $B$.
\item[(CM)] $14z_c=-(a+4b)$, $14z_A=13a-4b$ and $14z_B=-a+10b$, and the same in $w$.
\item[(OE)] The six forms $a$, $b$, $a-b$, $a+4b$, $13a-4b$ and $-a+10b$ are pairwise linearly independent. Hence at most one of them has an exponent larger than $\min(\alpha,\beta)$.
\item[(LF)] If $\alpha<\beta$, then $e(z_A)=e(z_B)=e(z_c)=\zeta_{AB}=\alpha$, by (CM) and (OE).
\item[(FC)] If $\alpha<\min(1,\beta)$, then $\alpha\ge-\max_y\omega_{Ay}$, the maximum over $y\in T\cup\{B\}$. Indeed, by (LF) and the far mode, $\zeta_{Ay}=\alpha$ for all $y$, so every term of the equation of $z_A$ has an exponent at least $-\frac12(\alpha+3\max_y\omega_{Ay})$, and so has $z_A$.
\end{itemize}

\emph{Class F/F.} Here $\varphi=1-c_B+x_{AB}$, with $c_B=\frac12(\beta+\bar\beta)$.
\begin{itemize}
\item If $\alpha\ge\beta$ and $\bar\alpha\ge\bar\beta$, then $\zeta_{AB}\ge\beta$ and $\omega_{AB}\ge\bar\beta$, so $\varphi\ge1$.
\item If $\alpha<\beta$ and $\bar\alpha\ge\bar\beta$, then $\zeta_{AB}=\alpha$ by (LF). If $\omega_{AB}\le\bar\alpha$, then (FC) shows that $\alpha\ge-\bar\alpha$, and $\varphi\ge1-\frac{\bar\alpha+\beta}2>0$. If $\omega_{AB}>\bar\alpha$, then $\bar\alpha=\bar\beta$ by (O5), and (FC) gives $\alpha\ge-\omega_{AB}$, so $x_{AB}\ge0$ and $\varphi\ge1-c_B>0$.
\item If $\alpha<\beta$ and $\bar\alpha<\bar\beta$, then (LF) and (FC) in both colours give $x_{AB}=c_A\ge0$, so $\varphi\ge1-c_B>0$.
\item The case $\alpha\ge\beta$, $\bar\alpha<\bar\beta$ is the mirror of the second.
\end{itemize}

\emph{Class F/Z.} The body $B$ is near in $z$, so $\beta\ge1>\alpha$, and $\zeta_{AB}=\alpha$ by (LF).
\begin{itemize}
\item If $\bar\alpha\le\bar\beta$, then $x_{AB}\ge0$ by (FC), so $\varphi\ge1+g'_B>0$.
\item If $\bar\alpha>\bar\beta$, then $\omega_{AB}=\bar\beta$. In Z1, $\varphi=\frac{1+\alpha}2$, and $\alpha\ge-\bar\alpha>-1$ by (FC). In Zs, $e(w_B)=\bar\beta$ by (LF) in $w$, and $e(T_{wB})=-\frac{3s_B+\bar\beta}2<e(W_{AB})$, so (R) for $w_B$ forces $\bar\beta=-s_B$. Then (R) for $z_B$ shows that $e(z_B)=e(T_{zB})=s_B\ne\alpha$, contradicting (LF).
\end{itemize}

\emph{Class Z/F.} Here $\zeta_{AB}=\beta$ and $\varphi=1+g_A+\frac{\omega_{AB}-\bar\beta}2$.
\begin{itemize}
\item If $\bar\alpha\ge\bar\beta$, then $\varphi\ge1+g_A\ge2-s_A>0$, with $s_A=1$ in Z1.
\item If $\bar\alpha<\bar\beta$, then $\omega_{AB}=\bar\alpha=e(w_A)$. In Z1, if $\bar\alpha<-1$, then $e(T_{wA})\ge-\frac{3+\bar\alpha}2>\bar\alpha$ and $e(W_{AB})=-\frac{3\beta+\bar\alpha}2>\bar\alpha$, contradicting (R). So $\bar\alpha\ge-1$ and $\varphi>\frac{1+\bar\alpha}2\ge0$. In Zs, (R) for $w_A$ forces $\bar\alpha=-s_A$, and then (R) for $z_A$ yields $e(z_A)=s_A\ne\beta$, a contradiction.
\end{itemize}

\emph{Class Z/Z.} Put $\zeta=\zeta_{AB}$. Then $\varphi=1+\frac\Psi2+\frac{\omega_{AB}-\bar\beta}2$, where $\Psi=2g_A+2g'_B+\zeta+\bar\beta$ is
\begin{center}
\small
\begin{tabular}{@{}rll@{\qquad}rll@{}}
\toprule
& $A$/$B$ & $\Psi$ & & $A$/$B$ & $\Psi$\\
\midrule
1 & Z1/Z1 & $\zeta-1$ & 6 & Zs$_l$/Zs$_h$ & $3-2s_A-s_B$\\
2 & Z1/Zs$_l$ & $s_B-1$ & 7 & Zs$_h$/Z1 & $s_A-1$\\
3 & Z1/Zs$_h$ & $1-s_B$ & 8 & Zs$_h$/Zs$_l$ & $s_A+s_B-2$\\
4 & Zs$_l$/Z1 & $2-2s_A$ & 9 & Zs$_h$/Zs$_h$ & $s_A-1-s_B+\zeta$\\
5 & Zs$_l$/Zs$_l$ & $s_B-2s_A+\zeta$ & 10 & Zs$_h$/Zs$_k$ & $s_A-s_B$\\
\bottomrule
\end{tabular}
\end{center}
In the combinations in which $A$ and $B$ are near different bodies, or exactly one of them is in Z1, the coefficients $a_1\ne b_1$ give $\zeta=1$. In the combinations $5$ and $9$, $\zeta\ge\min(s_A,s_B)$, with equality if $s_A\ne s_B$, by (O5).

(a) $\bar\alpha\ge\bar\beta$. Then $\omega_{AB}\ge\bar\beta$, and $\Psi>-2$ in every combination except $6$, so $\varphi>0$. In combination $6$, $e(z_A)=e(z_B)=1$ by (OE). If $\bar\alpha>\bar\beta$, then (R) for $w_B$ forces $\bar\beta=-s_B$ as in class F/Z, and then $e(T_{zB})=s_B$ and $e(Z_{AB})=\frac{3s_B-1}2$ are both larger than $e(z_B)=1$, contradicting (R). Let $\bar\alpha=\bar\beta=\nu$ and $u=e(Z_{AB})$.
\begin{itemize}
\item If $u>1$, then (R) for $z_A$ and $z_B$ forces $e(T_{zA})=e(T_{zB})=1$, so $s_A=s_B=s$ and $\nu=-\frac{2+s}3$. Then $e(T_{wA})=-\frac{4s-1}3<\nu\le e(w_A)$, so in (R) for $w_A$ we have $e(W_{AB})=e(T_{wA})$, that is, $\omega_{AB}=\frac{8s-11}3$, and $u=5-4s<1$, a contradiction.
\item If $u=1$ and $\omega_{AB}=\nu$, then $\nu=-1$, and $T_{wA}$, with the exponent $-\frac{3s_A-1}2<-1$, is the only term of least exponent in (R) for $w_A$, a contradiction.
\item If $u=1$ and $\omega_{AB}>\nu$, then $\omega_{AB}=-1$, and (OE) in $w$ gives $e(w_A)=e(w_B)=\nu$. By (R) for $z_A$ and $z_B$, $\nu\le-\frac{2+s_A}3<-1$ and $\nu\le-\frac{2+s_B}3$. Then (R) for $w_A$ and $w_B$ forces $\nu=-s_A=-s_B$, and $\varphi=2-s>0$ with $s=s_A=s_B$.
\item If $u<1$, then (R) for $z_A$ and $z_B$ yields $u=e(T_{zA})=e(T_{zB})$, so $s_A=s_B=s$ and $\omega_{AB}=\nu+\frac{s-1}3>\nu$. By (OE) in $w$, $e(w_A)=\nu$. If $\nu>-s$, then $e(T_{wA})<\nu$, and (R) for $w_A$ forces $e(T_{wA})=e(W_{AB})$, which means $s=1$. If $\nu<-s$, then (R) for $w_A$ gives $e(W_{AB})=\nu$, which means $\nu=-1-\frac{s-1}9>-s$. If $\nu=-s$, then $u=s>1$. Each case is a contradiction.
\end{itemize}

(b) $\bar\alpha<\bar\beta$. Then $\omega_{AB}=\bar\alpha=e(w_A)$, and (R) for $w_A$ gives $\bar\alpha\ge-\max(s_A,\zeta)$, with $s_A=1$ in Z1, and with equality in Zs if $s_A\ne\zeta$. The combinations give:
\begin{itemize}
\item $1$ and $7$: $\varphi\ge\frac{1-\bar\beta}2$;
\item $2$ and $8$: $\varphi\ge\frac{s_B-\bar\beta}2$;
\item $3$ and $10$: $\varphi\ge1-\frac{s_B+\bar\beta}2$;
\item $4$ and $6$: (OE) gives $e(z_A)=1$, while $\bar\alpha=-s_A$ and (R) for $z_A$ give $e(z_A)=s_A$, a contradiction;
\item $5$ with $\zeta=s_A\le s_B$: then $\bar\alpha\ge-s_A$, and in (R) for $w_B$, $e(T_{wB})=-\frac{3s_B+\bar\beta}2<-\frac{3s_A+\bar\alpha}2=e(W_{AB})\le\bar\alpha=e(w_B)$, a contradiction;
\item $5$ with $s_A=s_B=s<\zeta$: then $\bar\alpha=-\zeta$, and $\varphi=1-\frac{s+\bar\beta}2>0$;
\item $5$ with $\zeta<s_A$: then $\zeta=s_B<s_A$ and $\bar\alpha=-s_A$. The equations (R) give $e(z_A)=s_A$, $\bar\beta=2s_A-3s_B$ and $e(z_B)=4s_B-3s_A$. With $e(z_A-z_B)=s_B$ these are three distinct exponents among the forms of (OE), a contradiction;
\item $9$: $\varphi\ge\frac{1+s_A-s_B-\bar\beta}2>\frac{s_A-1}2$ if $\zeta\ge s_A$, and otherwise $\zeta=s_B$, $\bar\alpha=-s_A$ and $\varphi=\frac{1-\bar\beta}2$.
\end{itemize}
All these values are positive, by $\bar\beta<1$, $s_B+\bar\beta<2$ and $s>1$.

\emph{Class Z/W.} Here $\beta<1\le\alpha$ and $\bar\alpha<1\le\bar\beta$, so $\zeta_{AB}=e(z_A)=\beta$ and $\omega_{AB}=e(w_A)=\bar\alpha$ by (LF) in both colours. If $A$ is in Zs, then (R) for $w_A$ gives $\bar\alpha=-s_A$, and (R) for $z_A$ gives $e(z_A)=s_A\ne\beta$. If $B$ is in Ws, then in the same way (R) for $z_B$ gives $\beta=-s_B$, and (R) for $w_B$ gives $e(w_B)=s_B\ne\bar\alpha$. In Z1/W1, $\varphi=\frac{1+\bar\alpha}2$, and (R) for $z_A$ gives $\bar\alpha\ge-\beta$ or $\bar\alpha\ge-\frac{1+2\beta}3$, so $\bar\alpha\ge-\frac{1+2\beta}3>-1$.

Thus $\varphi>0$ in every class, which proves Lemma~\ref{lem:d5B}.

\section{Diagram 5 at \texorpdfstring{$P_1$}{P1}}\label{app:d5P1}

We prove Lemma~\ref{lem:P1d5}. Let $P$ be a place of diagram $5$ of a curve $C\subseteq Y_{P_1}$ with $U\not\equiv0$. By Lemma~\ref{lem:P1labels}(a) the $zw$-triangle $T$ contains $M$.

\emph{The triangle $T=\{M,h,h'\}$}, with the outer bodies $h''$ and $L$. Then $f_1=1+x_{h''M}-x_{h''h}-x_{h''h'}$. In the modes F, Z1, Zs$_M$ and Zs$_h$ of $h''$ this is $1-c$, $\frac{1-\bar\omega}2$, $\frac{s-\bar\omega}2$ and $\frac{2-s-\bar\omega}2$, and the mirror modes give the same values. All are positive, by $c,\bar\omega<1$, $s>1$ and $s+\bar\omega<2$.

\emph{The triangle $T=\{M,h,L\}$}, with the outer bodies $A=h'$ and $B=h''$, both of mass $36$. Then
\[
f_1=1+g_A+g_B-x_{AB},\qquad g_X=x_{XM}-x_{Xh}.
\]
The value of $g_X$ is $0$ in the modes F, Z1, W1, Zs$_L$ and Ws$_L$, $\frac{s_X-1}2$ in Zs$_M$ and Ws$_M$, and $-\frac{s_X-1}2$ in Zs$_h$ and Ws$_h$. Since $x_{AB}<1$, $f_1>0$ unless an outer body is near $h$. By the symmetry $A\leftrightarrow B$ and the colour exchange we may take $B$ in Zs$_h$. Then $f_1=1+g_A-\frac{s_B-1}2-x_{AB}$. We write $\sigma_B=e(T_{wB})=-\frac{3s_B+\bar\beta}2$ and $\tau_B=e(T_{zB})=-\frac{s_B+3\bar\beta}2$.

\emph{Tools.} We use the notation $a$, $b$, $\alpha$, $\beta$, $\bar a$, $\bar b$, $\bar\alpha$, $\bar\beta$ and $z_c$ of Appendix~\ref{app:d5B}, now with the masses of $P_1$.
\begin{itemize}
\item By Lemma~\ref{lem:tshape} the bodies $M$, $L$, $h$ are collinear at the leading order, with $z^\circ_t-z^\circ_c=\lambda_t\alpha_0$, $(\lambda_M,\lambda_L,\lambda_h)=\frac1{21}(-16,-9,5)$ and $\alpha_0\ne0$, and the same in $w$. A body $X$ near $t_0$ in $z$ has $e(z_X-z_c)=1$, with the coefficient $\lambda_{t_0}\alpha_0$ at the exponent $1$.
\item (R): $z_A=T_{zA}+36Z_{AB}$, $z_B=T_{zB}-36Z_{AB}$, and $49z_c=-36(T_{zA}+T_{zB})$, and the same in $w$. In each of these equations the least exponent is attained at least twice.
\item (TS): the exponents of $T_{zX}$ and $T_{wX}$ are those of their dominant terms in the modes Zs and Ws, and in F, since $\pm9\pm36\pm4\ne0$. In Z1 and W1 they are bounded below by $-\frac{1+3\bar\omega}2$ and $-\frac{3+\bar\omega}2$.
\item (CM), (OE): $121z_c=-36(a+b)$, $121z_A=85a-36b$ and $121z_B=-36a+85b$. The six forms $a$, $b$, $a-b$, $a+b$, $85a-36b$ and $-36a+85b$ are pairwise linearly independent, so all but at most one of them have the exponent $\min(\alpha,\beta)$. In particular, (LF): if $\alpha<\beta$, then $e(z_A)=e(z_B)=e(z_c)=\zeta_{AB}=\alpha$. For two bodies near the same $t_0$ in the same colour, $e(a-b)>1$ and the other five forms have the exponent $1$. For bodies near $t_0\ne t_1$, all six have the exponent $1$, since $\lambda_{t_0}\ne\lambda_{t_1}$, $\lambda_{t_0}+\lambda_{t_1}\ne0$ and $85\lambda_{t_0}\ne36\lambda_{t_1}$.
\item (O1), (O5), the absence of strokes at $A$ and $B$, and \cite[Lemma~3.3]{Tom26}.
\end{itemize}

\emph{$A$ in F} ($\alpha,\bar\alpha<1$, $g_A=0$, $x_{At}=c_A$). By (LF), $\zeta_{AB}=\alpha$.
\begin{itemize}
\item $\bar\alpha<\bar\beta$: then $x_{AB}=c_A$. By \cite[Lemma~3.3]{Tom26}, $c_A\le0$ or $\bar\beta\le-1$, and the latter also gives $c_A<0$. Hence $f_1\ge\frac{3-s_B}2>0$.
\item $\bar\alpha>\bar\beta$: then $x_{AB}=\frac{\alpha+\bar\beta}2<\frac{1+\bar\beta}2$, so $f_1>\frac{2-s_B-\bar\beta}2>0$.
\item $\bar\alpha=\bar\beta=\nu$: if $\omega_{AB}=\nu$, the previous bound holds. If $\omega_{AB}>\nu$, then $e(w_A)=e(w_B)=\nu$ by (OE) in $w$. If $\nu>-s_B$, then $\sigma_B<\nu$, so (R) for $w_B$ gives $e(W_{AB})=\sigma_B$, and (R) for $w_A$ needs $e(T_{wA})=-\frac{3\alpha+\nu}2=\sigma_B$, that is, $\alpha=s_B>1$, which is impossible. If $\nu<-s_B$, then (R) for $w_B$ gives $e(W_{AB})=\nu$, that is, $\omega_{AB}=-2\nu-3\alpha$, and in (R) for $z_A$ the term $Z_{AB}$, of exponent $4\alpha+3\nu<\alpha<e(T_{zA})$, is the only one of least exponent, a contradiction. If $\nu=-s_B$, then $\tau_B=s_B>\alpha$, so (R) for $z_B$ gives $e(Z_{AB})=\alpha$, that is, $\omega_{AB}=-\alpha$ and $x_{AB}=0$, and $f_1=\frac{3-s_B}2>0$.
\end{itemize}

\emph{$A$ in W1} ($\alpha<1\le\bar\alpha$). (LF) in both colours gives $x_{AB}=\frac{\alpha+\bar\beta}2$, so $f_1=\frac{3-s_B-\alpha-\bar\beta}2>0$.

\emph{$A$ in Z1, Zs$_M$ or Zs$_L$} ($g_A\ge0$). The coefficients of $a$ and $b$ at the exponent $1$ differ, so $\zeta_{AB}=1$ and $f_1\ge\frac{2-s_B-\omega_{AB}}2$. If $\omega_{AB}=\min(\bar\alpha,\bar\beta)$, then $f_1>0$. Otherwise $\bar\alpha=\bar\beta=\nu<\omega_{AB}$ and $e(w_A)=e(w_B)=\nu$.
\begin{itemize}
\item $\nu>-s_B$: (R) for $w_B$ gives $e(W_{AB})=\sigma_B$. In Z1 this is impossible, since $e(T_{wA})\ge-\frac{3+\nu}2>\sigma_B$. In Zs, (R) for $w_A$ forces $s_A=s_B=s$ and $\omega_{AB}=3s+\nu-3$. Then in (R) for $z_A$, $e(Z_{AB})-e(T_{zA})=4(1-s)<0$ forces $e(Z_{AB})=1$, that is, $\nu=2-3s<-s$, a contradiction.
\item $\nu<-s_B$: (R) for $w_B$ yields $\omega_{AB}=-2\nu-3$, so $e(Z_{AB})=4+3\nu<1$, and (R) for $z_A$ forces $e(T_{zA})=4+3\nu$. In Z1 this is impossible, since $e(T_{zA})\ge-\frac{1+3\nu}2$ needs $\nu\ge-1$. In Zs it gives $\nu=-\frac{8+s_A}9$ and $x_{AB}=\frac{s_A-1}9$, so $f_1>1-\frac12-\frac19>0$.
\item $\nu=-s_B$: then $e(W_{AB})\ge\nu$, that is, $\omega_{AB}\le2s_B-3$. In Z1, (R) for $z_A$ forces $e(Z_{AB})\ge1$, so $\omega_{AB}\le-1$ and $f_1\ge\frac{3-s_B}2$. In Zs, either $e(Z_{AB})\ge1$, with the same bound, or $e(Z_{AB})=e(T_{zA})=\frac{3s_B-s_A}2$, which gives $f_1=\frac76+g_A-\frac{s_A}6>0$.
\end{itemize}

\emph{$A$ in Ws$_{t_0}$.} (LF) in both colours gives $\zeta_{AB}=\alpha$ and $\omega_{AB}=\bar\beta$. In (R) for $z_B$, $\tau_B<e(Z_{AB})$, so $\alpha=\tau_B$. In (R) for $z_A$, $e(Z_{AB})>\alpha$, so $\alpha=e(T_{zA})=-\frac{3s_A+\alpha}2$, that is, $\alpha=-s_A$, and then $3\bar\beta=2s_A-s_B$. Hence
\[
f_1=\tfrac32+g_A-\tfrac{s_B}3+\tfrac{s_A}6\ge2-\tfrac{s_A+s_B}3>0 .
\]

\emph{$A$ in Zs$_h$} (both outer bodies near $h$ in $z$). Here $\zeta=\zeta_{AB}>1$, $e(z_A)=e(z_B)=e(z_c)=1$, and
\[
f_1=\frac{4-s_A-s_B-\zeta-\omega_{AB}}2 .
\]
By (O5) on $\{A,B,h\}$, $\zeta\ge\min(s_A,s_B)$, with equality if $s_A\ne s_B$.
\begin{itemize}
\item $\bar\alpha<\bar\beta$, after exchanging $A$ and $B$ if necessary. Then $\omega_{AB}=\bar\alpha=e(w_A)$. The least exponent in (R) for $z_A$ is attained by $T_{zA}$ and $Z_{AB}$, which gives $\zeta=s_A$, or by $z_A$ and $T_{zA}$, which gives $\bar\alpha=-\frac{2+s_A}3$ and $\zeta\le s_A$, or by $z_A$ and $Z_{AB}$, which gives $\bar\alpha=-\frac{2+\zeta}3$ and $\zeta\ge s_A$.
\begin{itemize}
\item[--] $\zeta=s_A$: by (O5), $s_B\ge s_A$, so $\tau_B<e(Z_{AB})\le1$ and $T_{zB}$ is the only term of least exponent in (R) for $z_B$, a contradiction.
\item[--] $\bar\alpha=-\frac{2+s_A}3$, $\zeta\le s_A$: if the least exponent in (R) for $z_B$ is attained by $Z_{AB}$, then $e(Z_{AB})\le1$, so $\zeta\ge s_A$, hence $\zeta=s_A$, and the previous case applies. Otherwise $\tau_B=1$, so $\bar\beta=-\frac{2+s_B}3$, and $\bar\alpha<\bar\beta$ gives $s_B<s_A$, so $\zeta=s_B$ by (O5). Since $\bar\alpha>-s_A$, $\sigma_A=-\frac{3s_A+\bar\alpha}2<\bar\alpha=e(w_A)$, and $e(W_{AB})=-\frac{3s_B+\bar\alpha}2>\sigma_A$. Hence $T_{wA}$ is the only term of least exponent in (R) for $w_A$, a contradiction.
\item[--] $\bar\alpha=-\frac{2+\zeta}3$, $\zeta\ge s_A$: (R) for $z_B$ needs $\tau_B\ge1$, so $\bar\beta\le-\frac{2+s_B}3$. With $\bar\alpha<\bar\beta$ this gives $s_B<\zeta$, hence $s_A=s_B=s<\zeta$ by (O5). Then $f_1=\frac73-s-\frac\zeta3$. Since $AB$ is not a stroke, $3\zeta+\bar\alpha<4$, so $\zeta<\frac74$ and $f_1>\frac73-\frac43\zeta>0$.
\end{itemize}
\item $\bar\alpha=\bar\beta=\nu$. If $s_A<s_B$, then $\zeta=s_A$, and the centre equation in $z$ gives $e(T_{zB})=1$, that is, $\nu=-\frac{2+s_B}3$. Then (R) for $z_A$ forces $e(Z_{AB})=1$, that is, $\omega_{AB}=-\frac{2+s_A}3>\nu$, so $e(w_A)=e(w_B)=\nu$ by (OE). Then (R) for $w_A$ gives $e(W_{AB})=\nu$, and (R) for $w_B$ needs $\sigma_B\ge\nu$, that is, $\nu\le-s_B$, so $s_B\le1$, which is impossible. The case $s_B<s_A$ is the same. If $s_A=s_B=s$, the centre equation in $z$ gives $-\frac{s+3\nu}2\le1$.
\begin{itemize}
\item[--] If $\omega_{AB}=\nu$, then (R) for $z_A$ forces $\zeta=s$, and $f_1=\frac{4-3s-\nu}2>0$, because $Ah$ is not a $w$-stroke, so $3s+\nu<4$.
\item[--] If $\omega_{AB}>\nu$, then $e(w_A)=e(w_B)=e(w_c)=\nu$ by (OE), and $\zeta\ge s$. Therefore $e(W_{AB})<\sigma$, where $\sigma=e(T_{wA})=e(T_{wB})=-\frac{3s+\nu}2$. In (R) for $w_A$ the least exponent is then attained by $w_A$ and $W_{AB}$, so $\nu=e(W_{AB})<\sigma$, that is, $\nu<-s$. The centre equation in $w$, with the exponents $\nu$, $\sigma$, $\sigma$, gives $\sigma\le\nu$, that is, $\nu\ge-s$, a contradiction.
\end{itemize}
\end{itemize}

Thus $f_1>0$ at every place of diagram $5$, which proves Lemma~\ref{lem:P1d5}.

\section{Proof of Lemma~\ref{lem:allcurves}}\label{app:allcurves}

\begin{proof}[Proof of Lemma~\ref{lem:allcurves}]
In \cite{Tom26} the condition $U\not\equiv0$ is part of the standing assumption of \cite[\S\S2.4 and~3]{Tom26} that $C$ is nontrivial, and a hypothesis of \cite[Theorem~3.12, Corollary~5.19, Theorem~5.37 and Proposition~7.1]{Tom26}. We check where $U$ enters the proofs.

(a) The fibres of the map $(u,v,p)\mapsto(r_{kl}^2)_{k<l}$ on $Y_m$ have at most $2^{13}$ points \cite[proof of Corollary~2.5]{Tom26}, so some $r_{kl}^2$ is non-constant on $C$. The rest is derived in \cite[\S2.4]{Tom26} from three facts: the $p_{kl}$ are units on $C$, one of them is non-constant, and the bounds \cite[(2.4)]{Tom26} hold on $Y_m$. The form \eqref{eq:bal} of the balancing condition follows, since $x(P)$ is a positive multiple of $(-\val_P\,p_{kl})_{k<l}$ \cite[\S3.1]{Tom26}. These steps do not use $U$.

(b) In the derivation of \cite[Table~1]{Tom26} in \cite[\S3.2 and Appendix~A]{Tom26}, the condition $U\not\equiv0$ enters only through \cite[Lemma~3.3]{Tom26}, whose proof uses that $U=I$ is a nonzero constant on $C$. The lemma is used only for $a+b\le\frac43$ in diagram $7$, $c\le\frac13$ in diagram $10$, $c=0$ in diagram $14$ and the exclusion of diagram $16$. Without it the derivations give the stated types. For diagram $14$ this is \cite[Lemma~3.7]{Tom26}, case (A) with $0\le c<1$ and case (B) with $a=1+t<2$. The derivation for diagram $9$ uses that $U$ is constant on $C$ \cite[Lemma~2.4(b)]{Tom26}, which holds for every irreducible curve. No other step of these derivations uses $U$. For diagram $5$ we do not use the hulls of \cite[\S3.3]{Tom26}. Their models use \cite[Lemma~3.3]{Tom26} and, in the relations (I) and (V) of \cite[\S B.1]{Tom26}, that $U=I$ is a nonzero constant on $C$. We use only (O4) on the $zw$-triangle and \cite[Lemma~3.4]{Tom26}, which applies since the other two bodies have no strokes.

(c) None of these proofs uses \cite[Lemma~3.3]{Tom26}. The proofs of \cite[Lemmas~3.1, 3.2, 3.4, 3.6 and~3.7, Theorems~3.9 and~3.13 and Proposition~7.1]{Tom26}, with \cite[Appendices~C and~E]{Tom26}, do not use $U$, $V$ or $I$. The rows of \cite[Table~1]{Tom26} that they use, for diagrams $2$ and $3$, are covered by (b). In the proof of \cite[Theorem~3.12]{Tom26} the mass conditions follow from \cite[Lemma~3.1]{Tom26} and the inputs of \cite[\S2.6]{Tom26}, without $U$. The proofs of \cite[Corollary~5.19 and Theorem~5.37]{Tom26} expand $V$ at the place \cite[Lemmas~5.3 and~5.39]{Tom26}. Through \cite[Lemmas~5.1 and~5.38]{Tom26} they use two facts: the gradient of $V$ vanishes on $X_m$ \cite[Lemma~2.3]{Tom26}, and $V$ is constant on $C$ \cite[Lemma~2.4]{Tom26}. Both hold for every irreducible curve. The identity \cite[(5.1)]{Tom26} is used only for $q=3$, $5$ and $3+\alpha$ with $0<\alpha<2$, where it does not involve the value of $V$ on $C$. The proof of \cite[Theorem~5.37]{Tom26} also uses the type of diagram $9$, which (b) covers. In the proof of \cite[Theorem~3.13(a)]{Tom26}, case (A) of \cite[Lemma~3.7]{Tom26} includes every $c\in[0,1)$.
\end{proof}

\section*{Data availability}
The supplementary material, with the programs, their outputs and the checksums of all files, is available at \url{https://doi.org/10.5281/zenodo.23444951}. The DOI \url{https://doi.org/10.5281/zenodo.23444948} refers to all versions of this paper and resolves to the latest one.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}